\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,xcolor}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{theoremcorollary}{Corollary}[theorem]

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}

\newcommand{\HH}{\mathbb H}
\newcommand{\Gg}{\mathbb R/\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\per}{\operatorname{per}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\ind}{\mathbf 1}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,d}

\newcommand{\CDF}{C}
\newcommand{\XX}{\mathcal X}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title{Gap labels and exact root counts for free convolutions}
\author{Seokho Jin\thanks{Department of Mathematics, Chung-Ang University,
84 Heukseok-ro, Dongjak-gu, Seoul 06974, Republic of Korea;
School of Mathematics, Korea Institute for Advanced Study,
85 Hoegiro, Dongdaemun-gu, Seoul 02455, Republic of Korea.
Email: \texttt{archimed@cau.ac.kr}.}}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\rho$ be the ordinary free convolution of the empirical
root laws of monic degree-$n$ polynomials. Their finite free
convolution has exactly $n\rho(I)$ roots, counted with
multiplicity, in each interval or arc $I$ with endpoints
outside $\operatorname{supp}\rho$. This holds for any number
of real-rooted additive or unit-circle multiplicative inputs,
and for two multiplicative inputs with nonnegative roots.
The finite and ordinary circular output laws also have equal
mean angles at each cut in a gap.

For arbitrary input laws, gap labels are cumulative masses on
the line and normalized mean angles on the circle. Every output
label is a sum modulo one of input labels, one per input.
Under boundary subordination, each pair of gaps of two
non-point-mass circular laws matches at most one output gap,
answering a question of Belinschi, Bercovici and Ho.
For two inputs with $m_1,m_2$ support components, the sharp
maximum number of output components is $m_1m_2$ in all three
operations, improving the earlier additive bound $2m_1m_2-1$
for compactly supported laws.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}
We study the number of connected components in the
support of an ordinary free convolution and the
exact root counts of the corresponding finite free
convolution.

For monic real-rooted degree-$n$ polynomials $p,q$
with roots $a_j,b_j$, their finite free additive
convolution \cite{MSS} is
\[
 (p\boxplus_n q)(x)
 =\E_\pi\prod_{j=1}^n(x-a_j-b_{\pi(j)}),
\]
where $\pi$ is a uniform permutation of $\{1,\ldots,n\}$.
This operation is associative and preserves
real-rootedness \cite[Theorem~1.3]{MSS}.

Let $p_1,\ldots,p_L$ be such polynomials, and let $\mu_i$ be their
empirical root laws, assigning mass $1/n$ to each root counted
with multiplicity. Write $\boxplus$ for free addition of probability
laws and put
\[
 P_n=p_1\boxplus_n\cdots\boxplus_n p_L,\qquad
 \rho=\mu_1\boxplus\cdots\boxplus\mu_L.
\]
For a real-rooted polynomial $r$, let $N_r(x)$ denote the
number of its roots in $(-\infty,x]$, counted with multiplicity.
For a probability measure $\mu$ on $\R$, put
$C_\mu(x)=\mu((-\infty,x])$.

A gap is a connected component of the complement
of the support. For $x\notin\supp\rho$, we seek
restrictions on $nC_\rho(x)$ and ask whether
\[
 N_{P_n}(x)=nC_\rho(x).
\]

The extremal-root bound in \cite[Theorem~4.2]{Sri},
applied also to reflected inputs, places the finite
roots in the convex hull of $\supp\rho$.
Marcus \cite[slide~40]{MarcusSlides} states support
inclusion for two inputs. Even support inclusion
does not determine the number of roots in each
separated component.

Replication means replacing each $p_i$ by $p_i^k$,
for an integer $k\ge1$, without changing its empirical
root law.
For fixed $L$, iterating \cite[Theorem~1.3]{F}
gives convergence of the replicated additive
output laws to $\rho$ in Kolmogorov distance as
$k\to\infty$, but not exact counts in a prescribed degree.

We consider free addition on $\R$ and free multiplication
$\boxtimes$ on $[0,\infty)$ and on
$\T=\{z\in\C:|z|=1\}$.
All measures are Borel probability measures.

\subsection*{Gap labels and support components}
For laws on $\R$ or $[0,\infty)$, gaps are taken
in $\R\setminus\supp\mu$ and labeled by $C_\mu(x)\bmod1$
for any point $x$ in the gap. Put
\begin{equation}
 S(\mu)=\{0\}\cup
 \{C_\mu(x)\bmod1:x\notin\supp\mu\}.
 \label{G-eq-1}
\end{equation}
The added label $0$ ensures the component-count
identity below even if there is no unbounded gap.

On the circle, we use mean angles instead of cumulative
masses. To express them analytically, put
\begin{equation}
 L_\mu(z)=\int_\T\log(1-z\xi)\dd\mu(\xi),\qquad |z|<1,
 \label{G-eq-2}
\end{equation}
where the logarithm is chosen to vanish at $z=0$.
If $e^{\ii x}\notin\supp\mu$, this function extends
holomorphically across $e^{-\ii x}$. Put
\begin{equation}
 Q_\mu(x)=\frac{x}{2\pi}
              +\frac1\pi\Im L_\mu(e^{-\ii x}),\qquad
 S_{\T}(\mu)=
 \{Q_\mu(x)+\tfrac12\bmod1:
                 e^{\ii x}\notin\supp\mu\}.
 \label{G-eq-3}
\end{equation}
At a gap point $e^{\ii x}$, the quantity
$Q_\mu(x)+1/2$ is the mean of the angles taken in
$(x,x+2\pi)$, divided by $2\pi$.

For gap angles $a<b<a+2\pi$, equation \eqref{G-eq-6}
gives $Q_\mu(b)-Q_\mu(a)=\mu(\{e^{\ii t}:a<t<b\})$.
Thus labels are constant on each gap and distinct
modulo one on different gaps.
Rotation by $e^{\ii a}$ adds $a/(2\pi)$ to each label.
Full support gives $S_\T(\mu)=\varnothing$.
All label sumsets are taken in $\Gg$.

\begin{theorem}[Gap-label inclusion]\label{thm:labels}
For every finite number $L\ge1$ of inputs,
\begin{equation}
\begin{aligned}
 S(\mu_1\boxplus\cdots\boxplus\mu_L)
     &\subseteq S(\mu_1)+\cdots+S(\mu_L), && \mu_i\text{ on }\R,\\
 S(\mu_1\boxtimes\cdots\boxtimes\mu_L)
     &\subseteq S(\mu_1)+\cdots+S(\mu_L),
                     && \mu_i\text{ on }[0,\infty),\\
 S_{\T}(\mu_1\boxtimes\cdots\boxtimes\mu_L)
     &\subseteq S_{\T}(\mu_1)+\cdots+S_{\T}(\mu_L),
                     && \mu_i\text{ on }\T .
\end{aligned}
\label{G-eq-4}
\end{equation}
In particular, a circular input with full support
forces the output to have full support.
\end{theorem}

For compactly supported laws on the real line,
the potential identity is given in
\cite[Eq.~(1.16)]{AJ}; for nonnegative laws it
follows from \cite[Eqs.~(6.4) and (6.8)--(6.10)]{AJ}
in reciprocal variables.
Section~\ref{sec:labels} treats unbounded supports,
derives the circular identity \eqref{G-eq-8},
and obtains the gap-label inclusions by taking
boundary imaginary parts.

For compactly supported real laws with finitely many
support components, the $K_0$ argument in
Section~\ref{sec:labels} places the cumulative mass at an
output gap in the additive group generated by the input
component masses.
The sumset restriction in Theorem~\ref{thm:labels}
is in general strictly stronger.

For example, if $\rho=\mu_1\boxplus\mu_2$ for two two-point
laws with left masses $1/3$ and $1/5$, the group restriction
is $C_\rho(x)\in(1/15)\mathbb Z$ in gaps, whereas
\eqref{G-eq-4} gives
\[
 S(\rho)\subseteq\{0,3/15,5/15,8/15\}\pmod1.
\]
We do not assert that every allowed label occurs.

For a circular law $\mu$, put
$C_\mu^{\rm rec}
=\{u\in\T:u^{-1}\notin\supp\mu\}$.
Its connected components are the reciprocal gaps.

For non-point-mass inputs, by \cite[Theorem~6.3]{BBH},
boundary subordination maps each reciprocal output
gap into the product of two reciprocal input gaps.

\begin{theorem}[Circular matching components]
\label{prop:BBH}
Let $A,B$ be non-point-mass probability measures
on $\T$.
For every pair of reciprocal gaps $J_1,J_2$ of
$A,B$, at most one reciprocal gap of $A\boxtimes B$
has its image under boundary subordination contained
in $J_1\times J_2$.
\end{theorem}

This answers the matching-component question following
\cite[Theorem~6.3]{BBH}.
By \eqref{G-eq-9}, two output gaps matched to the same
pair of input gaps have the same label and hence coincide.
The equivalent formulation and proof are given in
Section~\ref{sec:labels}.

Let $c(\mu)$ be the number of support components,
including isolated atoms, and put $m_i=c(\mu_i)$.
On the line, $c(\mu)=|S(\mu)|$; on the circle,
$c(\mu)=\max\{1,|S_\T(\mu)|\}$, whenever either side
is finite (Section~\ref{sec:labels}).

Moreillon and Schnelli \cite[Theorems~1.4 and~1.5]{MS} obtained
component and cusp bounds under density assumptions.
For the free sum $\rho$ of two compactly supported real laws
with $m_1,m_2<\infty$, Belinschi, Bercovici and Ho
\cite[Corollary~2.4]{BBH} obtained $c(\rho)\le2m_1m_2-1$
without density assumptions.
The gap-label inclusion gives the following bound without
compactness or density assumptions.

\begin{corollary}[Number of support components]\label{cor:count}
Write $\rho$ for the output law in Theorem~\ref{thm:labels}. Suppose $m_i<\infty$ for every $i$. In all three geometries,
\begin{equation}
       c(\rho)\le\prod_{i=1}^L m_i .
       \label{G-eq-5}
\end{equation}
For real addition and nonnegative multiplication,
$c(\rho)$ is bounded above by the cardinality of
the corresponding sumset in \eqref{G-eq-4}.
For circular multiplication the bound is the maximum
of one and the cardinality of the corresponding sumset.
\end{corollary}

Ordering the inverse subordination branches gives
a further upper bound (Section~\ref{sec:order}).

\begin{theorem}[Component bounds]\label{OL:main}
Let $\rho$ be the ordinary free convolution of $L\ge1$
probability laws $\mu_i$ under any of the three operations above.
Assume $m_i<\infty$ and put $I=\{i:m_i\ge2\}$.

If $|I|\ge2$, then
\[
 c(\rho)\ \le\ \min\left\{\prod_i m_i,\quad
               2\sum_{\substack{i<j\\i,j\in I}}m_i m_j\right\}.
\]
For $|I|\le1$ the product bound applies.
For each operation and any prescribed positive
integers $m_1,\ldots,m_L$, there also exist input laws $\mu_i$,
each supported on $m_i$ pairwise disjoint intervals or arcs
with square-root edge densities, such that
\[
 c(\rho)\ge
 \max_{1\le h\le L}m_h
 \left(1+\sum_{j\ne h}(m_j-1)\right).
\]
\end{theorem}

For two inputs the sharp maximum is $m_1m_2$.
For fixed $L\ge3$ and $m_1=\cdots=m_L=m\ge2$,
the upper and lower bounds have the same order $m^2$.

\begin{theorem}[Two points per input]\label{OL:two}
For each of the three operations, the maximum possible
number of support components of the convolution of $L\ge1$
probability laws, each supported at exactly two points,
is $2L$.
\end{theorem}

In particular, a real linear combination of $L$ free projections
with traces in $(0,1)$ has at most $2L$ spectral components
in a $C^*$-algebra with a faithful tracial state.
The bound is attained for suitable traces and coefficients;
see Section~\ref{sec:envelope}.

\subsection*{Exact finite root counts}
For empirical input laws of common degree $n$,
Theorem~\ref{thm:labels} gives $nC_\rho(x)\in\mathbb Z$
at every gap point for addition and nonnegative
multiplication.
On the circle, each nonempty input label set lies
in a single coset of $(1/n)\mathbb Z/\mathbb Z$,
and so does the output label set if nonempty.
Thus \eqref{G-eq-6} gives $n\rho(I)\in\mathbb Z$
for every arc $I$ with endpoints outside $\supp\rho$.

For spiked Wigner deformations, Capitaine et al.\
\cite[Theorem~7.1]{CDFF} proved that on either side
of a fixed compact interval avoiding limiting support
and outliers, eigenvalue counts agree with the
corresponding counts under subordination almost surely
in sufficiently large dimensions.
Here the counts are deterministic and exact in every degree.

\begin{theorem}[Real additive counts]\label{thm:add}
Let $p_1,\ldots,p_L$ be monic real-rooted polynomials
of the same degree $n\ge1$.
Let $\mu_i$ be their empirical root laws and put
\[
 P_n=p_1\boxplus_n\cdots\boxplus_n p_L,\qquad
 \rho=\mu_1\boxplus\cdots\boxplus\mu_L.
\]
Write $N_p(x)$ for the number of roots at most $x$,
with multiplicities, and
$\CDF_\rho(x)=\rho((-\infty,x])$.
Then
\[
 N_{P_n}(x)=n\CDF_\rho(x)
 \qquad(x\notin\supp\rho).
\]
In particular, every root of $P_n$ belongs to
$\supp\rho$.
If $a<b$ both lie outside $\supp\rho$, then the number
of roots of $P_n$ in $(a,b)$ is $n\rho((a,b))$.
Moreover,
\begin{equation}
 \big|N_{P_n}(x)-n\CDF_\rho(x)\big|\le1
 \qquad(x\in\R).
 \label{AC-eq-1}
\end{equation}
\end{theorem}

For $m=2^k n$, $k\ge0$, let $P_m$ be the output
after $m/n$-fold replication and put
$D_m(x)=N_{P_m}(x)-mC_\rho(x)$.

Section~\ref{sec:pairing} uses the doubling inequality
\eqref{AC-eq-2}
(\cite[Theorem~1.6]{KSY} for two inputs and
\cite[Theorem~1.4]{Yu} for any finite number of
additive inputs) to prove \eqref{AC-eq-1}.
At gap points, this bound, gap-label integrality and root pairing
give $D_{2m}(x)=D_m(x)$ whenever $D_m(x)\ne0$.

Using \cite[Theorem~4.8]{APV},
Sections~\ref{sec:firstcorrection}--\ref{sec:boundary}
show that every weak-* limit of $D_m$ vanishes almost
everywhere in gaps away from zeros of the Cauchy
transform of $\rho$.
This rules out a persistent nonzero discrepancy
on any open gap subinterval.

For the roots $y_1\ge\cdots\ge y_n$ of $P_n$,
\eqref{AC-eq-1} gives
\[
 \rho((y_i,\infty))\le\frac{i}{n},\qquad
 \rho([y_i,\infty))\ge\frac{i-1}{n}.
\]
For two inputs, these give the inequalities in
\cite[Conjecture~6.2]{Schubr} at roots with
$\rho(\{y_i\})=0$.
At atoms, the distinction between open and closed
tails is necessary; see Section~\ref{sec:exactadd}.

For monic degree-$n$ polynomials $p,q$ with roots $a_j,b_j$,
the finite free multiplicative convolution is
$(p\boxtimes_n q)(x)=\E_\pi\prod_{j=1}^n(x-a_jb_{\pi(j)})$.
For real-rooted inputs, at least one with only nonnegative roots,
Kunisky, Spielman and Yu \cite[Proposition~1.9]{KSY} bounded
the largest finite root by the right endpoint of the ordinary
free support. For two nonnegative inputs,
Theorem~\ref{thm:add} and the binary replication
inequality \eqref{AC-eq-2} give the following.

\begin{theoremcorollary}[Binary nonnegative multiplicative counts]
\label{cor:nonnegative}
Let $p,q$ be monic polynomials of degree $n\ge1$
with nonnegative roots.
With $\mu_p,\mu_q$ their empirical root laws, put
\[
 R_n=p\boxtimes_n q,\qquad
 \rho=\mu_p\boxtimes\mu_q.
\]
Then
\[
 N_{R_n}(x)=n\CDF_\rho(x)
 \qquad(x\notin\supp\rho).
\]
In particular, every root of $R_n$ belongs to
$\supp\rho$.
If $a<b$ both lie outside $\supp\rho$, then the number
of roots of $R_n$ in $(a,b)$ is $n\rho((a,b))$.
Moreover,
\[
 \big|N_{R_n}(x)-n\CDF_\rho(x)\big|\le1
 \qquad(x\in\R).
\]
\end{theoremcorollary}

When all roots $b_j$ of $q$ are positive,
the permutation formula gives
\[
 R_n(x)=\left(\prod_j b_j\right)
 \left[p\boxplus_n\prod_j(t+x/b_j)\right]_{t=0}.
\]
Section~\ref{sec:exactadd} uses this reduction and
Theorem~\ref{thm:add} to obtain
$\operatorname{sgn}R_n(x)=(-1)^{n\rho((x,\infty))}$
for $x\notin\supp\rho$.
The discrepancy bound then gives
\[
 N_{R_n}(x)-nC_\rho(x)\in
 2\mathbb Z\cap[-1,1]=\{0\}.
\]
Continuity handles zero input roots.
The argument does not cover three or more
nonnegative inputs.

For circular multiplication, let $\xi_{ij}\in\T$,
$1\le i\le L$, $1\le j\le d$, and use the reciprocal
polynomials
\[
 P_i(z)=\prod_{j=1}^d(1-z\xi_{ij}),\qquad
 \mu_i=\frac1d\sum_{j=1}^d\delta_{\xi_{ij}}.
\]
For independent uniform permutations $\pi_i$
of $\{1,\ldots,d\}$, define
\[
 R(z)=\E_\pi\prod_{j=1}^d
 \left(1-z\prod_{i=1}^L\xi_{i,\pi_i(j)}\right)
 =\prod_{j=1}^d(1-z\lambda_j).
\]
The monic polynomial $x^dR(1/x)$ is the finite free
multiplicative convolution of the polynomials
$\prod_j(x-\xi_{ij})$. Its roots $\lambda_j$ belong to
$\T$ \cite[Proposition~2.17]{Kab}.

Put
\[
 \nu=\frac1d\sum_{j=1}^d\delta_{\lambda_j},\qquad
 \rho=\mu_1\boxtimes\cdots\boxtimes\mu_L.
\]
\begin{theorem}[Circular multiplicative counts]\label{EC:main}
For every $d,L\ge1$,
\[
 \supp\nu\subseteq\supp\rho.
\]
Moreover, for every $z\in\T$ with
$z^{-1}\notin\supp\rho$,
\[
 \int_\T\arg(1-z\xi)\dd\nu(\xi)
 =
 \int_\T\arg(1-z\xi)\dd\rho(\xi).
\]
Here $\arg$ is principal.
Consequently every arc $I$ with endpoints outside
$\supp\rho$ contains exactly $d\rho(I)$ of the
$\lambda_j$, counted with multiplicity.
\end{theorem}

For $z=e^{-\ii x}$, the equality of these
integrals is equivalent to equality of the
mean angles in $(x,x+2\pi)$ by \eqref{G-eq-3}.
Arc counts alone determine only the differences
of these means between cuts.

\subsection*{Positivity for centered lists}
The proof of Theorem~\ref{EC:main} reduces to the
positivity of the following coefficient functional.

For integers $d,L\ge1$, let
$a_i=(a_{i1},\ldots,a_{id})$ be real lists
and let $c\in[-1,1]$.
Use commuting variables $\varepsilon_j$
with the relations
\[
 \varepsilon_j^2=2c\varepsilon_j-1.
\]
Let $F=F(a_1,\ldots,a_L;c)$ be the constant
coefficient of
\[
 \E_\pi\prod_{i=1}^L\prod_{j=1}^d
 (1+a_{i,\pi_i(j)}\varepsilon_j)
\]
after reduction to degree at most one in
each $\varepsilon_j$.
The $\pi_i$ are independent uniform permutations
of $\{1,\ldots,d\}$.

\begin{theorem}[Positivity for centered lists]\label{EC:pos}
Suppose that $\sum_j a_{ij}=0$ for each $i$, and set
\[
 v_i=\frac1d\sum_{j=1}^d a_{ij}^2,\qquad
 T=\sum_{i=1}^L\frac{v_i}{1+v_i}.
\]
If $T\le1$, then $F>0$ for every $d,L\ge1$
and every $c\in[-1,1]$.
\end{theorem}

For two lists,
\[
 F=\frac1{d!}\per\bigl((1-a_{1j}a_{2k})_{j,k=1}^d\bigr),
\]
where $\per$ denotes the permanent, and the condition
$T\le1$ is equivalent to $v_1v_2\le1$.
This case follows from the doubling inequality of
\cite[Theorem~1.2]{KSY}; see Section~\ref{sec:circ}.

For three lists, the factor in the permutation
average at a single position, with $x_i$ an
entry from the $i$th list, is
\[
 1-x_1x_2-x_1x_3-x_2x_3-2cx_1x_2x_3.
\]
For example, if $c=0$ and all three lists
are $(1,-1/3,-1/3,-1/3)$, then $T=3/4$,
but the factor is $-2$ when $x_1=x_2=x_3=1$.
Thus positivity in Theorem~\ref{EC:pos} concerns
the full average, not individual factors.
The circular application uses only $T<1$ and $|c|<1$.

The proof in Section~\ref{sec:positive} reduces by
symmetry and multiaffinity to lists taking at most two values.
For $L\ge3$ nonconstant centered two-valued lists with $T\le1$,
Lemma~\ref{EC:corr} combines two lists into one, up to
a positive factor, and corrects one extreme entry to
restore centering without increasing $T$.

The correction uses the matrix identity \eqref{EC:matrix},
derived from Marcus's finite free position theorem
\cite[Definition~5.1 and Lemma~5.4]{MarcusFinite},
and the variance bound of Lemma~\ref{EC:curv}.
Real stability implies that all nonzero first partial
derivatives at a real zero of $F$ have the same sign.
These facts allow induction on $L$ to exclude zeros.

For the circular application, remove point-mass inputs
by rotation; if at most one remains,
Theorem~\ref{EC:main} is immediate.
Otherwise fix $z\in\T$ with $z^{-1}\notin\supp\rho$.
For the boundary subordination values $u_i$
in the reciprocal input gaps, put
\[
\begin{gathered}
 \beta=\beta_\rho(z)=\beta_{\mu_i}(u_i),\qquad
 \beta_\mu(w)=\int_\T\frac{d\mu(\xi)}{1-w\xi},\\
 a_{ij}=
 \frac{(1-u_i\xi_{ij})^{-1}-\beta}{\ii|\beta|},
 \qquad c=\frac{\Im\beta}{|\beta|}.
\end{gathered}
\]
The lists $a_i$ are real and centered, and $|c|<1$.
Equations \eqref{OL:stab} and \eqref{EC:factor} give
\[
 1-T=\frac{\beta(\beta-1)}
             {z\beta_\rho'(z)}>0,\qquad
 R(z)=\beta^{d(L-1)}\prod_iP_i(u_i)\,F.
\]
Theorem~\ref{EC:pos} therefore gives $R(z)\ne0$.

Under $m$-fold replication, write $R_{md}$ and $F_{md}$
for the replicated polynomial and coefficient functional.
Since $T$ is unchanged,
\[
 \frac{R_{md}(z)}{R(z)^m}
 =\frac{F_{md}}{F^m}>0.
\]

Section~\ref{sec:circ} scales the centered lists to
zero at fixed $\beta,z,u_i$, preserving this positivity.
Throughout the deformation, the difference of the
replicated and original mean arguments is continuous
and belongs to $\frac{2\pi}{md}\mathbb Z$.
It vanishes at the zero lists and hence also at
the original lists.
The ordinary free laws need not remain gapped.

For fixed $L$, weak convergence under replication
\cite[Proposition~2.17]{Kab} gives the mean-argument
equality in Theorem~\ref{EC:main}.
The arc counts follow from \eqref{G-eq-6}.

Replacing each real input root $a$ by $e^{\ii sa}$
and letting $s\downarrow0$ at fixed degree,
Section~\ref{sec:tangent} derives the exact
additive gap counts from Theorem~\ref{EC:main}.
Section~\ref{sec:pairing} independently proves
the global discrepancy bound \eqref{AC-eq-1}.
\section{Logarithmic potentials and gap labels}\label{sec:labels}
We first relate the number of gap labels to the number of
support components, then prove the inclusions in \eqref{G-eq-4}.
On the line, an internal gap is a bounded component of
$\R\setminus\supp\mu$. The function $C_\mu$ is constant on each
gap. Internal gap labels lie in $(0,1)$ and are strictly ordered:
an intervening support point has a neighborhood of positive mass
between two gap points. Every unbounded gap has label $0$ modulo one.
A nonempty closed subset of the line has one fewer internal gap than
support components whenever either number is finite. Thus
$c(\mu)=|S(\mu)|$ whenever either count is finite.

On the circle, choose real angular representatives
$a<b<a+2\pi$ of two gap points. Then
\begin{equation}
 Q_\mu(b)-Q_\mu(a)
       =\mu(\{e^{\ii t}:a<t<b\}).
 \label{G-eq-6}
\end{equation}
In fact, if $t-x$ is not a multiple of $2\pi$,
\[
 \arg(1-e^{\ii(t-x)})
       =\tfrac12((t-x)\bmod 2\pi)-\tfrac\pi2.
\]
Integrating this formula yields \eqref{G-eq-6}, since the gap points
have no atoms. Since $Q_\mu(x+2\pi)=Q_\mu(x)+1$, the label modulo
one is independent of the angular representative. It is constant on
each gap by \eqref{G-eq-6}. If $e^{\ii a}$ and $e^{\ii b}$ lie in distinct gaps, both arcs
between them meet the support and have positive mass. Thus
$0<Q_\mu(b)-Q_\mu(a)<1$ by \eqref{G-eq-6}.
For proper support, gaps and support components alternate and
are equal in number whenever either count is finite. Including full support, we obtain
$c(\mu)=\max\{1,|S_{\T}(\mu)|\}$ whenever either count is finite.
This proves Corollary~\ref{cor:count} once \eqref{G-eq-4} is proved.
There is no assertion that every allowed label is attained.

\subsection{The circle}

For $u\in C_\mu^{\rm rec}$ define
\begin{align*}
 \psi_\mu(u)&=\int_\T\frac{u\xi}{1-u\xi}\dd\mu(\xi),\\
 V_\mu(u)&=\int_\T
 \left|\frac{u\xi}{1-u\xi}-\psi_\mu(u)\right|^2
 \dd\mu(\xi).
\end{align*}

We prove the last inclusion in \eqref{G-eq-4}. It suffices to treat two
inputs, denoted $A,B$, with $\rho=A\boxtimes B$. Point masses act
by rotation, for which \eqref{G-eq-4} is immediate from \eqref{G-eq-3}. For non-point
masses we use the subordination functions $u,v$ of
\cite[Theorem 6.1]{BBH}. Put
\[
 \beta_\mu(z)=1-z L_\mu'(z)
    =\int\frac{\dd\mu(\xi)}{1-z\xi},
 \qquad \eta_\mu(z)=1-\frac1{\beta_\mu(z)}.
\]
The subordination relations are
\begin{equation}
 \eta=\eta_\rho(z)=\eta_A(u(z))=\eta_B(v(z)),
 \qquad u(z)v(z)=z\eta,\qquad
 \beta=\frac1{1-\eta}.
 \label{G-eq-7}
\end{equation}
The functions $u,v$ vanish at zero; no assumption on first moments
is required. If $\eta_\rho\equiv0$, then $\rho$ is Haar and there
are no output gaps. Otherwise $\Re\beta>1/2$ in the disk, so use the
logarithm of $\beta$ that vanishes at zero. The logarithmic identity
on the disk is
\begin{equation}
 \boxed{\quad L_\rho(z)=L_A(u(z))+L_B(v(z))+\log\beta.\quad}
 \label{G-eq-8}
\end{equation}
To verify it, differentiate the right side where $z,u,v,\eta\ne0$.
The first two derivatives sum to
$-(\beta-1)(u'/u+v'/v)$, and
$u'/u+v'/v=1/z+\eta'/\eta$, whereas
$\beta'/\beta=(\beta-1)\eta'/\eta$.
The result is $-(\beta-1)/z=L_\rho'(z)$. Both sides are holomorphic
and agree at zero.

Let now $z\in\T$ with $z^{-1}\notin\supp\rho$. By
\cite[Theorem 6.3]{BBH}, $u,v$ are continuous there,
$|u|=|v|=1$ and $u^{-1}\notin\supp A$, $v^{-1}\notin\supp B$.
On a compact subarc of a reciprocal gap of a measure $\mu$,
$\Re(1-z\xi)$ is uniformly positive for $\xi\in\supp\mu$.
Hence the logarithms in \eqref{G-eq-8} have boundary values
with the same determinations as in the disk. At a reciprocal gap
point $w$, $\beta_\mu(w)=1+\psi_\mu(w)$.
At the output gap
point $\Re\beta=1/2$, and \eqref{G-eq-7} gives
\[
             \eta=-\bar\beta/\beta,\qquad uv=z\eta .
\]
For $w=e^{-\ii x}$ in a reciprocal gap, write the gap label in exponential form as
\[
    \ell_\mu(w)=-w^{-1}\exp(2\ii\Im L_\mu(w))
                =e^{2\pi\ii(Q_\mu(x)+1/2)}.
\]
Exponentiating the imaginary part of \eqref{G-eq-8} and using \eqref{G-eq-7} yields the
exact identity
\begin{equation}
\begin{aligned}
 \ell_\rho(z)
 &=-z^{-1}e^{2\ii\Im L_A(u)}e^{2\ii\Im L_B(v)}
                                          \frac{\beta}{\bar\beta}\\
 &=\frac{uv}{z\eta}\ell_A(u)\ell_B(v)
   =\ell_A(u)\ell_B(v).
\end{aligned}
\label{G-eq-9}
\end{equation}
This proves \eqref{G-eq-4} for two factors, hence for all finite products.
It also shows that full support of one factor forces full support
of the product, with no first-moment hypothesis.

For non-point-mass laws $A,B$ on $\T$ put
\[
 E_{A,B}=\{(u,v)\in C_A^{\rm rec}\times C_B^{\rm rec}:
                         \psi_A(u)=\psi_B(v)\},
\]
and let $D_{A,B}$ be the subset of $E_{A,B}$ satisfying
$V_A(u)V_B(v)<|\psi_A(u)(1+\psi_A(u))|^2$.

Theorem~\ref{prop:BBH} is equivalent to the statement
that $D_{A,B}\cap(J_1\times J_2)$ is either empty
or connected for every pair of connected components
$J_1,J_2$ of $C_A^{\rm rec},C_B^{\rm rec}$.

We also show that each connected component of
$E_{A,B}$ contains at most one component of $D_{A,B}$.

\begin{proof}[Proof of Theorem~\ref{prop:BBH}]
By \cite[Theorem 6.3]{BBH}, $z\mapsto(u(z),v(z))$
is a homeomorphism $C_\rho^{\rm rec}\to D_{A,B}$.
The image of a connected component of $C_\rho^{\rm rec}$
is contained in a single pair of input gaps by continuity. If two
distinct output gaps were mapped into $J_1\times J_2$, equation
\eqref{G-eq-9} would give them the same label, contrary to \eqref{G-eq-6}.
Thus
$D_{A,B}\cap(J_1\times J_2)$ is the image of one gap, or empty.
The coordinate projections of a connected component of $E_{A,B}$
are connected, so it cannot meet two distinct pairs of input gaps.
The assertion follows.
\end{proof}

\subsection{The real line}

We now prove the first inclusion in \eqref{G-eq-4}.
Let $\HH=\{z\in\C:\Im z>0\}$. For a probability measure $\mu$ put
\[
 G_\mu(z)=\int_\R\frac{\dd\mu(t)}{z-t},
 \qquad z\in\HH\cup(\R\setminus\supp\mu).
\]
Set $F_\mu(z)=1/G_\mu(z)$ wherever $G_\mu(z)\ne0$.
For $\rho=A\boxplus B$, the subordination functions $u,v:\HH\to\HH$
of \cite[Theorem 4.1]{BBH} satisfy
\begin{equation}
 F=F_\rho(z)=F_A(u)=F_B(v),\qquad u+v=z+F,
 \qquad u(\ii y)/(\ii y),\ v(\ii y)/(\ii y)\longrightarrow1.
 \label{G-eq-10}
\end{equation}
For a point-mass input the same identities reduce to translation.

For compactly supported laws the integrated subordination identity
at real $z$ above the sum of the upper support endpoints is given in
\cite[Eq.~(1.16)]{AJ}. For compactly supported $\mu$ set
\[
 \Phi_\mu(z)=\int\log(z-t)\dd\mu(t).
\]
For a law with unbounded support use instead
\[
 \Phi_\mu(z)=\int(\log(z-t)-\log|\ii-t|)\dd\mu(t).
\]
In both potentials, $\arg(z-t)\in(0,\pi)$ for $z\in\HH$.
We use the same determination for $\log F_\rho(z)$.
In the second formula the integrand is bounded in $t$ locally
uniformly in $z\in\HH$. In both cases $\Phi_\mu$ is holomorphic,
$\Phi_\mu'=G_\mu$, and $\Im\Phi_\mu(z)=\int\arg(z-t)\dd\mu(t)$.
The derivative of
$\Phi_A(u)+\Phi_B(v)-\log F$ is
$(u'+v'-F')/F=1/F$, using \eqref{G-eq-10}. Hence
$\Phi_A(u)+\Phi_B(v)-\log F-\Phi_\rho$ is constant.
This constant is real:
as $z=\ii y\to\ii\infty$, each potential has imaginary part tending
to $\pi/2$ by bounded convergence and \eqref{G-eq-10}, and
$\arg F_\rho(\ii y)\to\pi/2$. If $A,B$ are compactly supported,
the constant is zero, since $\Phi_\sigma(z)=\log z+o(1)$
along the asymptotic branches at imaginary infinity. In all cases
we have proved
\begin{equation}
 \Im\Phi_\rho(z)=\Im\Phi_A(u)+\Im\Phi_B(v)-\arg F .
 \label{G-eq-11}
\end{equation}

In each internal gap of $\rho$ choose $x$ with $G_\rho(x)\ne0$;
such a point exists because $G_\rho$ has strictly negative derivative
in the gap. By \cite[Proposition 4.3]{BBH}, $u,v$ have finite
real values outside the respective input supports. Passing to the
boundary in \eqref{G-eq-11} uses bounded convergence for the arguments.
At a real gap point $y$, $\Im\Phi_\mu(y)=\pi(1-C_\mu(y))$;
the argument of the nonzero real $F$ is either $0$ or $\pi$.
Consequently
\begin{equation}
 C_\rho(x)\equiv C_A(u(x))+C_B(v(x))\pmod1.
 \label{G-eq-12}
\end{equation}
The label $0$ belongs to both input sets by definition.
Associativity gives \eqref{G-eq-4} for any finite number of inputs.

\subsection{The nonnegative line}

For compactly supported nonnegative laws, the logarithmic-potential
identity follows from \cite[Eqs.~(6.4) and (6.8)--(6.10)]{AJ},
after passing to reciprocal variables. The regularization below
permits unbounded supports.

For a probability measure on $[0,\infty)$, set
\[
 \widetilde L_\mu(z)=\int\log\frac{1-zt}{1+t}\dd\mu(t),
 \qquad z\in\C\setminus[0,\infty).
\]
The ratio in the logarithm stays bounded and bounded away from
zero, locally uniformly in $z$, as $t$ ranges over $[0,\infty)$.
Use the branch real for $z<0$. For $\Im z>0$, the integrand
has nonpositive imaginary part. The regularized potential is holomorphic
and $1-z\widetilde L_\mu'(z)=\beta_\mu(z)$, with the same definition
of $\beta_\mu,\eta_\mu$ as on the circle.

A factor $\delta_0$ gives the trivial output $\delta_0$; a positive
point mass gives a dilation, leaving the real gap labels unchanged.
Otherwise the subordination identities in
\cite[Theorem 5.1]{BBH} are exactly \eqref{G-eq-7}, with $u,v$ mapping the
slit plane into itself, negative real on the negative axis.
For $z\in\HH$, $\Im\beta_\rho(z)>0$, and for $z<0$, $\beta_\rho(z)>0$. The same derivative
calculation as in \eqref{G-eq-8} gives
\begin{equation}
 \Im\widetilde L_\rho(z)
   =\Im\widetilde L_A(u)+\Im\widetilde L_B(v)
          +\Im\log\beta .
 \label{G-eq-13}
\end{equation}
The additive constant in the identity of the holomorphic
potentials is real, since all terms are real on the negative axis.

For an internal gap of $\rho$ choose $x>0$ in the gap and write
$z=1/x$. Avoid $\beta_\rho(z)=0,1$.
This is possible because
$\beta_\rho'(z)=\int t/(1-zt)^2\dd\rho(t)>0$ in the gap unless
$\rho=\delta_0$, already handled. By the boundary continuity in
\cite[Theorem~5.1]{BBH}, $u,v$ take continuous extended boundary values.
Since $\eta_A,\eta_B$ map $\HH$ into $\HH$ and $\eta_\rho$ is real
and finite on a reciprocal gap subinterval around $z$, these boundary
values are extended real. Schwarz reflection after a Cayley transform
gives meromorphic continuation across that subinterval.
The maps are nonconstant by \eqref{G-eq-7}, so we may choose the point
away from their isolated poles, zeros and critical points. Local
inversion continues $\eta_A,\eta_B$ across the corresponding finite
real values, with real values there. At such a positive value $w$,
\[
 \eta_\mu(w)=\eta_\rho(z)
 =1-\frac1{\beta_\rho(z)}\ne1.
\]
Hence $\beta_\mu=1/(1-\eta_\mu)$ extends
holomorphically across $w$ with real values
on the real axis, and $G_\mu(1/w)=w\beta_\mu(w)$.
Stieltjes inversion gives $1/w\notin\supp\mu$.
In the upper half-plane, using principal arguments, we have
$\arg u+\arg v=\arg z+\arg\eta$; the integer ambiguity is zero
by approach to the negative axis.
Consequently both $u,v$ are positive for $\beta<0$ or $\beta>1$,
and exactly one is positive for $0<\beta<1$. The domain in
\cite[Theorem 5.7]{BBH}, in the version of 13 August 2024, requires both
reciprocal variables to be positive; the preceding argument also covers
$0<\beta<1$.
For real nonzero $w$, put $q_\mu(w)=\mu\{t:wt>1\}$, which is zero
for $w<0$ and equals $\mu((1/w,\infty))$ for $w>0$.
If $w<0$, or if $w>0$ and $1/w\notin\supp\mu$, bounded convergence
of the arguments gives $\Im\widetilde L_\mu(w)=-\pi q_\mu(w)$.
The upper boundary argument of $\beta$ is $0$ or $\pi$, according
to its sign. Therefore \eqref{G-eq-13} gives the exact identity
\begin{equation}
 \rho((x,\infty))=q_A(u)+q_B(v)-\boldsymbol{1}_{\{\beta<0\}}.
 \label{G-eq-14}
\end{equation}
Modulo one the negative of each tail is an input CDF label (zero for
a negative reciprocal variable), proving the desired binary inclusion.
Every internal gap has such a representative; all other labels
in \eqref{G-eq-1} are $0$. Associativity gives the middle inclusion
in \eqref{G-eq-4} for any finite number of inputs.

\paragraph{The group generated by the component masses.}

For compactly supported laws $\mu_i$ on the line with finitely
many support components, put $A_i=C(\supp\mu_i)$ with the faithful
trace $f\mapsto\int f\dd\mu_i$.
The images of the $K_0(A_i)$ generate the $K_0$-group of the
reduced free product.

For two inputs this follows from Germain's theorem as stated in
\cite[Theorem~1]{DR}, since both algebras are nuclear.
For more inputs, apply the six-term exact sequence for the full
free product at each step. Since $K_1(\C)=0$, the map from the
direct sum of the two input $K_0$-groups is onto.
The input traces, including the trace on each intermediate
reduced free product, are faithful. Thus the quotient from the
full to the reduced free product is a $KK$-equivalence at each
step \cite[Sections~2--4]{FG}.

The component projections generate each $K_0(A_i)$.
Let $a_i$ be the coordinate function in $A_i$
and let $\rho=\mu_1\boxplus\cdots\boxplus\mu_L$.
For $x\notin\supp\rho$, the spectral projection
\[
 \boldsymbol1_{(-\infty,x]}
 \left(\sum_i a_i\right)
\]
belongs to the reduced free product by
continuous functional calculus. Its trace $C_\rho(x)$ therefore belongs
to the additive group generated by the input component masses.

\paragraph{Consequences.}
In the binary case, if one input has connected support and the other has finitely many components, the output has no more components than the latter. If each input support has finitely many components and each component mass is an integer multiple of $1/n$, the output has at most $n$ components: on the line the input labels lie in $(1/n)\mathbb Z/\mathbb Z$, and on the circle each nonempty label set lies in a coset of this group.

\section{Ordering and sharp component bounds}\label{sec:order}
Use the notation of Theorem~\ref{OL:main}. For nonnegative
multiplication we use the right-tail labels, the negatives modulo one
of the labels in \eqref{G-eq-1}. A factor $\delta_0$ in a nonnegative
product gives the output $\delta_0$. Other point-mass inputs can
be removed by translation, dilation or rotation.

For $L$ factors, iterate the binary subordination identities.
Write $F_i=F_{\mu_i}$ and $\beta_i=\beta_{\mu_i}$.
In the real additive case, the input arguments $u_i$ satisfy
\[
 F_i(u_i)=F_\rho(z)=t,\qquad \sum_i u_i=z+(L-1)t .
\]
For multiplication, use the reciprocal variable $z$
and write $W(u,a)=(1-ua)^{-1}$, with $\beta_\mu$
and $\eta_\mu$ as in Section~\ref{sec:labels}.
For $\beta=\beta_\rho(z)$ and $\eta=\eta_\rho(z)$ we thus have
\begin{equation}\label{OL:prod}
 \eta_{\mu_i}(u_i)=\eta,\qquad \prod_i u_i=z\eta^{L-1}.
\end{equation}
If $\eta_\rho\equiv0$ on the circle, then $\rho$ is Haar and
there is nothing to count. A free convolution of non-point-mass inputs
is not a point mass.
For addition this follows from $\Im F_\mu(w)>\Im w$ for a
non-point-mass law, and for circular multiplication from
multiplicativity of the first moment. For nonnegative multiplication,
if $z<0$ all $u_i<0$ and $\eta<0$ by subordination, so the
output is not $\delta_0$. For any non-point-mass input, writing
$W=(1-u_i a)^{-1}$ with $a$ distributed according to $\mu_i$,
we have
\[
u_i\beta_i'(u_i)=\E W^2-\E W
=\beta(\beta-1)+\operatorname{Var} W<0.
\]
Thus $\beta(\beta-1)/(u_i\beta_i'(u_i))$ is strictly greater
than one. Differentiating \eqref{OL:prod} gives
\[
 \frac{\beta(\beta-1)}{z\beta_\rho'(z)}
 =
 \sum_i\frac{\beta(\beta-1)}
 {u_i\beta_i'(u_i)}-(L-1)>1.
\]
For a positive point mass, the expression on the left equals one.

For addition and circular multiplication, choose a point $x$
in each output gap. For nonnegative multiplication, choose $x>0$
only in the internal gaps and count the label $0$ separately.
Call these points cuts. Set $z=x$ for addition and $z=x^{-1}$
for multiplication. At every binary step avoid the zeros, poles
and critical points excluded by the boundary continuations in
Section~\ref{sec:labels}. For nonnegative multiplication also avoid
$\beta=0,1$. Such regular cuts exist because the common transform
is nonconstant. The input coordinates $u_i$ lie in input gaps for
addition, in reciprocal input gaps for circular multiplication,
and in positive reciprocal input gaps or on the negative axis
for nonnegative multiplication.
In the nonnegative case the principal arguments in the upper half-plane
satisfy
\[
 \sum_i\arg u_i=\arg z+(L-1)\arg\eta.
\]
The integer ambiguity is zero on approaching the negative axis.
Thus for $\beta>1$ or $\beta<0$ all $u_i$ are positive; for
$0<\beta<1$ exactly one is positive. Iterating \eqref{G-eq-14} gives
\begin{equation}\label{OL:tail}
 \rho((x,\infty))=\sum_i q_{\mu_i}(u_i)-(L-1)\ind_{\{\beta<0\}},
 \qquad z=1/x.
\end{equation}
For addition and on the circle, the labels of the corresponding
input gaps sum modulo one to the output label by \eqref{G-eq-12}
and \eqref{G-eq-9}, respectively.

\subsection{Order of the inverse branches}\label{sec:ordcoord}
At a cut as above, let $a$ be distributed according to $\mu_i$.
For addition define
\[
 Z_i=\frac{t}{u_i-a}-1,\qquad
 w_i=\frac1{F_i'(u_i)}=\frac1{1+\E Z_i^2}.
\]
For multiplication define the inverse logarithmic derivative
\begin{equation}\label{OL:weights}
 w_i=\frac{\eta}{u_i\eta_{\mu_i}'(u_i)}
 =\frac{\beta(\beta-1)}{u_i\beta_i'(u_i)}.
\end{equation}
For $\eta>0$ use the positive square root, and on the circle,
where $\eta=e^{i\theta}$ with $0<\theta<2\pi$,
use $\sqrt\eta=e^{i\theta/2}$. In these cases set
\[
Z_i=\frac{W(u_i,a)-\beta}{\beta\sqrt\eta}.
\]
The variable $Z_i$ is real and centered: on the circle
$\beta\sqrt\eta=\ii|\beta|=\ii/(2\sin(\theta/2))$ and
$\Re W=\Re\beta=1/2$. Since
\[
 \beta^2\eta=\beta(\beta-1),\qquad
 u_i\beta_i'(u_i)=\E W(u_i,a)^2-\beta,
\]
we have $w_i=1/(1+\E Z_i^2)$.
For the output put $w_\rho=1/F_\rho'(z)$ for addition and
$w_\rho=\eta/(z\eta_\rho'(z))$ for multiplication.
Differentiating the subordination identities gives
\begin{equation}\label{OL:stab}
 w_\rho=\sum_i w_i-(L-1), \qquad \sum_i(1-w_i)<1
\end{equation}
in these cases, since the same weight formulas for $\rho$ give
$w_\rho>0$. For negative $\eta$ on the nonnegative line, $w_\rho<0$
since $z>0$ and $\eta_\rho'(z)>0$, so the last inequality reverses.
The single positive $u_i$ determines the label by \eqref{OL:tail}.

When the weights are positive, \eqref{OL:stab} allows at most
one index with $w_i\le1/2$.
On the circle, we will also use \eqref{OL:stab} in
Section~\ref{sec:circ} to verify the variance bound in
Theorem~\ref{EC:pos}.

For two cuts in the same input coordinate, suppress the index
and denote the second cut by a prime. Use the same random
variable $a$ with law $\mu_i$ at the two cuts.
If $w,w'>1/2$, Cauchy--Schwarz gives $|\E ZZ'|<1$.
Subtracting resolvents, for distinct $u,u'$ we have
\begin{align}
 \E ZZ'&=\frac{t'-t}{u'-u}-1 &&\text{for addition},\label{OL:ordA}\\
 \E ZZ'&=\frac{u'\eta-u\eta'}{(u-u')\sqrt\eta\sqrt{\eta'}} &&\text{for multiplication}.\label{OL:ordM}
\end{align}
In fact $\E WW'=(u\beta-u'\beta')/(u-u')$. Equal parameter values
at such cuts force $u=u'$, since otherwise $\E ZZ'=-1$.

In \eqref{OL:ordA}, $t<t'$ implies $u<u'$. For $0<\eta<\eta'$
in \eqref{OL:ordM}, $u>u'>0$ would give $\E ZZ'<-1$. Thus the
positive input cuts in reciprocal coordinates also move in increasing
order, even across $\eta=1$. No continuity across a missing part
of the parameter domain is used.

\subsection{Counting gap labels}\label{sec:countlabels}
For the circle, order by $\theta$ and write $\alpha=\arg u$ and
$\Delta\alpha=\alpha'-\alpha$.
For two cuts with $w,w'>1/2$ and
$0<\Delta\theta=\theta'-\theta<2\pi$, equation
\eqref{OL:ordM} becomes
\[
 \E ZZ'
 =-\frac{\sin((\Delta\alpha-\Delta\theta)/2)}
         {\sin(\Delta\alpha/2)}.
\]
Since $|\E ZZ'|<1$, we obtain
\[
 \sin(\Delta\alpha-\Delta\theta/2)>0.
\]
Order the cuts with $w_i>1/2$ by $\theta$.
Choose a real representative of the first value of $\alpha-\theta/2$.
The last inequality places every later value, modulo $2\pi$, in
the open interval of length $\pi$ following it. Choose the lifts
in that interval. The same pairwise inequality makes these lifts
strictly increasing. Adding $\theta/2$ back, the lifted $\alpha$'s
increase with total span less than $2\pi$. The reciprocal input
gaps are therefore visited in cyclic order, with at most one circuit
of the circle. Inverting the reciprocal coordinates reverses this order.

\lead{Counting}
If one circular input has full support,
Theorem~\ref{thm:labels} implies that the output
has full support. We may therefore assume that
every circular input label set is nonempty.
Use the regular cuts chosen above.
In the cases of positive weights, order the points by $t$, $\eta$,
or $\theta$, respectively. In coordinate $i$ prescribe its input
label at each point with $w_i>1/2$; a coordinate with just one
label is fixed. The prescribed entries occur in the order proved
above and agree at ties. On a line adjoin the all-zero tuple at
both ends of the list; the label $0$ belongs to every input label set.
On the circle read the list cyclically. Fill the entries between
consecutive prescribed labels with the earlier label, independently
in each coordinate. If none is prescribed in a circular coordinate,
keep that coordinate constant. Close the list after one turn and
insert intermediate tuples so that one coordinate changes at a time.
This gives a closed walk $P$ on the product of the label sets,
with at most $m_i$ changes in coordinate $i$.

By \eqref{OL:stab}, at most one coordinate
has $w_i\le1/2$ at each positive-weight cut.
All other coordinates agree with their prescribed
labels on $P$. Thus the actual input tuple differs
from the corresponding vertex of $P$ in at most
one coordinate.
For $0<\beta<1$ in the nonnegative case, \eqref{OL:tail} instead
gives a tuple differing from the all-zero vertex in at most one
coordinate. Coordinates outside $I$ are fixed. Omitting a possibly
exceptional coordinate $i\in I$ leaves a closed walk with at most
$\sum_{j\in I\setminus\{i\}}m_j$ changes and hence at most
$\max\{1,\sum_{j\in I\setminus\{i\}}m_j\}
=\sum_{j\in I\setminus\{i\}}m_j$ distinct vertices, since $|I|\ge2$.
Restoring any of the $m_i$ labels and summing over $i$ bounds the number
of output labels by
\[
\sum_{i\in I}m_i\sum_{j\in I\setminus\{i\}}m_j
=2\sum_{\substack{i<j\\i,j\in I}}m_i m_j .
\]
This finishes the upper bound.

\lead{A converse needed for lower bounds}
For real addition choose real input cuts $u_i$ with common
$F_i(u_i)=t\ne0$ and positive weights $w_i$. If $\sum_i(1-w_i)<1$,
there is an output cut with these branches. The binary case follows
from \cite[Theorem 4.5]{BBH}, since $(1/w_1-1)(1/w_2-1)<1$.
By \eqref{OL:stab}, merging two inputs preserves the sum of $1-w_i$.
Induction with the same common value $t$ proves the assertion.

\subsection{Sharpness and the lower bound}\label{sec:lower}
Fix a distinguished index $h$, and for addition take $\mu_h$ uniform
on $m_h$ distinct points $a_1<\cdots<a_{m_h}$. On the right of each
$a_j$, for small common $t>0$, the inverse of $F_h$ is
\[
 u_{hj}(t)=a_j+t/m_h+O(t^2),\qquad w_{hj}(t)\longrightarrow 1/m_h.
\]
Indeed $G_h$ has a simple pole of residue $1/m_h$ there. Choose a small interval $(0,\epsilon)$ on which all these inverse branches exist with weights above $1/(2m_h)$. For each $i\ne h$ choose $m_i-1$ distinct points inside $(0,\epsilon)$, distinct also between inputs. Give these points positive masses
whose total over all inputs $i\ne h$ is less than $1/(2m_h)$,
and put the remaining mass of each law at zero.

Choose one sample $t$ in each of the
$1+\sum_{i\ne h}(m_i-1)$ successive open intervals between the
listed points and the endpoints. At all these finitely many samples
the other inputs have branches $u_i(t)\to t$ with $w_i(t)\to1$ as
the small masses vanish, by the implicit function theorem away from
the listed poles.
Since the samples avoid the atoms, choose the
small masses sufficiently small so that at every sample $t$,
\[
 \mu_i((u_i(t),\infty))=\mu_i((t,\infty))
 \qquad(i\ne h)
\]
and
\[
 \sum_{i\ne h}(1-w_i(t))
 <\frac1{2m_h}<w_{hj}(t)
 \qquad(1\le j\le m_h).
\]
Thus the additive converse in Section~\ref{sec:countlabels} applies
to every pair $(j,t)$.
The resulting labels are
\[
 \frac{j}{m_h}-\sum_{i\ne h}\mu_i((t,\infty))
      \pmod1,\qquad 1\le j\le m_h.
\]
For fixed $j$, the sum of the tails strictly decreases through
the samples. Since it lies in $[0,1/(2m_h))$, labels corresponding to
distinct $j$ lie in disjoint intervals modulo one. This proves the
lower bound for addition, including the exterior label.

\lead{Transfer of the construction}
Represent the input laws by bounded freely independent self-adjoint
operators $A_i$ in a tracial $W^*$-probability space with faithful trace,
and put $S=\sum_i A_i$. For positive multiplication use $1+sA_i$,
for small $s>0$. Form positive operators recursively by $H_{s,1}=1+sA_1$
and $H_{s,k}=(1+sA_k)^{1/2}H_{s,k-1}(1+sA_k)^{1/2}$. The law
of $H_s=H_{s,L}$ is the desired free multiplicative convolution,
and in operator norm
\[
 H_s=1+s\sum_i A_i+O(s^2).
\]
For the circle put $U_s=\prod_i e^{\ii sA_i}$. The two rescaled
selfadjoint operators satisfy
\[
 \frac{H_s-1}{s}\longrightarrow S,\qquad
 (\ii s)^{-1}\log U_s\longrightarrow S
\]
in operator norm as $s\downarrow0$, the second by
$U_s=1+\ii sS+O(s^2)$ and the principal logarithm.
In a faithful tracial model the support of the spectral law of a
normal element equals its spectrum. Thus the corresponding spectra
converge in Hausdorff distance and their laws converge weakly.
Select finitely many separating cuts and intermediate support points
in the additive construction. By Hausdorff convergence, the chosen
cuts remain outside the spectrum and the intervening spectral pieces
remain nonempty. On the circle the complement of a small spectral
arc gives the exterior gap. This proves the lower bound in all three
geometries.

Here we used the limit for $U_s$ to transfer examples from
real addition to circular multiplication.
In Section~\ref{sec:tangent} we use the same limit to deduce
the exact additive gap count from the circular arc count
at fixed degree.

Replace each atom by a measure of the same mass with semicircular
density on a small interval (in angular coordinates on the circle).
Choose these intervals disjoint within each input. Couple each atom
with its replacement within its supporting interval, then take free
products of the couplings. The perturbations are arbitrarily small
in norm, so the same finite separations persist. This proves
Theorem~\ref{OL:main}. In particular two-point laws for every input
already yield $2L$ components before replacing the atoms by measures
with densities.

\subsection{Two-point inputs}\label{sec:twopt}
We prove the matching upper bound in Theorem~\ref{OL:two}. In the nonnegative case first take both atoms positive;
atoms at zero are treated in Section~\ref{sec:envelope}.
Each input has two inverse branches.
When both branch weights are positive, write
$\ell_i$ for the smaller weight and call the
label of the larger weight the reference label.
Either label may be chosen at a tie.

The two weights sum to one in each of the
formulas below. A nonreference choice in
coordinate $i$ requires, by \eqref{OL:stab},
\[
 1-\ell_i+\sum_{j\ne i}\ell_j<1,
 \qquad\text{or equivalently}\qquad
 \ell_i>\sum_{j\ne i}\ell_j.
\]

\lead{Addition}
For mass $p$ at $a$ and $1-p$ at $b_0>a$, put $c=(2p-1)(b_0-a)$ and $h=2\sqrt{p(1-p)}(b_0-a)$. The two inverse branches and weights are
\[
 u_\pm=\frac{a+b_0+t\pm\sqrt{(t-c)^2+h^2}}2,\qquad
 w_\pm=\frac12\left(1\pm\frac{t-c}{\sqrt{(t-c)^2+h^2}}\right).
\]
Use $g=1/t$. Away from ties, the reference label is the interior
one exactly when $cg>1$. Indeed, the lower branch is interior
for $t>0$ and the upper branch for $t<0$. Put
\[
 D_i(g)=|1-c_i g|/h_i.
\]
Then
\[
 2\ell_i=1-\frac{D_i(g)}{\sqrt{D_i(g)^2+g^2}}.
\]
At fixed $g$, the smaller weight is largest
where $D_i(g)$ is smallest.
The all-exterior tuple is included in the reference list near $g=0$.

\lead{Positive multiplication}
First let $0<a<b_0$. Put $M=pa+(1-p)b_0$, $N=pb_0+(1-p)a$, $r=ab_0$, $H=MN-r>0$. Solving $\eta=u(M-ru)/(1-Nu)$ gives
\[
 u_\pm=\frac{M+N\eta\pm\sqrt{\mathcal{D}}}{2r},\qquad
 \mathcal{D}=(N\eta-M)^2+4H\eta,\qquad
 w_\pm=\frac12\left(1\pm\frac{N\eta-M}{\sqrt \mathcal{D}}\right).
\]
The discriminant also equals $(M+N\eta)^2-4r\eta$ and is positive on the real axis. Take $g=\beta$. For $\eta>0$ the larger weight corresponds to the interior cut exactly when $(N-M)g>N$. This uses the larger root for the interior when $0<\eta<1$, the smaller when $\eta>1$. Put
\begin{equation}\label{OL:dist}
 D_i(g)=\frac{|(N_i-M_i)g-N_i|}{\sqrt{H_i}},
\end{equation}
so that
\[
 2\ell_i=1-\frac{D_i(g)}
 {\sqrt{D_i(g)^2+4g(g-1)}}.
\]
The smaller weight is again largest for the smallest $D_i(g)$.

For $0<g<1$ one has $\eta<0$. Every reference label is exterior, as given by the same linear inequality. Exactly one input $i$ uses the positive root $u_+$, which lies between $1/b_0$ and $1/a$. All other inputs use $u_-<0$. Write $w_+=-e_i$ and $w_-=1+e_i$, where
\[
 e_i=\frac12\left(
 \frac{D_i(g)}{\sqrt{D_i(g)^2-4g(1-g)}}-1\right)>0.
\]
Because $\sum_j w_j-(L-1)<0$, one has $e_i>\sum_{j\ne i}e_j$. Again the largest $e_i$ occurs at the smallest $D_i(g)$. By \eqref{OL:tail} the output label has just the indicated interior entry. Hence the same minimizing-index condition applies also on $0<g<1$.

\lead{Circular multiplication}
Rotate the two points of an input measure to $e^{i\gamma},e^{-i\gamma}$ with $0<\gamma<\pi$ and masses $p,1-p$. Such rotations merely rotate the output. Put $c=\cos\gamma$, $\sigma=(2p-1)\sin\gamma$, $h=\sqrt{1-c^2-\sigma^2}>0$. Write $\eta=e^{2iv}$ with $0<v<\pi$. The preceding quadratic with $M=c+i\sigma$, $N=c-i\sigma$, $r=1$ gives
\begin{gather*}
 u_\pm=e^{iv\pm i\phi},\quad \cos\phi=c\cos v+\sigma\sin v,\quad \phi\in(0,\pi),\\
 w_\pm=\tfrac12\left(1\pm
 \frac{c\sin v-\sigma\cos v}{\sqrt{h^2+(c\sin v-\sigma\cos v)^2}}\right).
\end{gather*}
Each branch stays in its own reciprocal gap: $u_\pm\to e^{\pm i\gamma}$
as $v\downarrow0$, the weights are positive, and a pole of $\beta$
cannot occur for $0<v<\pi$. Put $g=\cot v$. If $c=\sigma=0$, fix either reference branch
throughout. Otherwise the reference changes when $c-\sigma g$
changes sign.
Put $D_i(g)=|c_i-\sigma_i g|/h_i$. Then
\[
 2\ell_i=1-\frac{D_i(g)}
 {\sqrt{D_i(g)^2+1+g^2}}.
\]
The smaller weight is largest for the smallest $D_i(g)$.

In all three cases each reference label changes at most once along
the real $g$-axis, and a nonreference choice can occur only at the
unique minimizing index of the functions $D_i(g)$, each the absolute
value of an affine function of $g$.

\subsection{Counting the changes of reference branches}\label{sec:envelope}
First assume the functions $D_i(g)$ are nonconstant with distinct
zeros. Ties are immaterial since one can choose a generic representative
in every open output gap, and the common parameter varies strictly
there. The reference tuple takes at most $L+1$ values.
The sequence of minimizing indices on open intervals, with successive
duplicates removed, has length at most $2L-1$. Indeed two absolute
affine functions with distinct zeros have at most two intersections,
so there is no alternating subsequence $i,j,i,j$ with $i\ne j$.
Split the sequence at the occurrences of its first index. The sets
of indices in the intervening nonempty blocks and the possible final
block are pairwise disjoint; otherwise an alternating subsequence
$i,j,i,j$ occurs. If the first index occurs $k$ times, there are at least
$k-1$ nonempty blocks. Induction gives length at most
$k+2(L-1)-(k-1)=2L-1$.

Each of the $L$ distinct zeros belongs to a
run of its own minimizing index. On that run,
only this coordinate changes its reference
label. Both choices of that coordinate
therefore occur among the reference tuples.
On every other run the reference tuple is constant, so switching the
minimizing coordinate contributes at most one additional tuple. The
total is bounded by
\[
 (L+1)+(2L-1-L)=2L.
\]
The reference tuple is defined on the whole real parameter axis,
whether or not the parameter is realized by an output gap.
At $g=0$ for addition and $g=0,1$ for nonnegative multiplication the
reference labels agree on the two sides, so a run straddling a break
is counted only once. Constant functions, coincident zeros and atoms
at zero on the positive line follow by approximation. Weak convergence
alone would not prevent a small amount of mass from filling a gap;
we use strict inequalities at chosen cuts.

Fix a finite collection of distinct output labels. For nonnegative
multiplication, represent the label $0$, if present, by the
all-exterior tuple. For each remaining label choose a regular cut,
avoiding ties unless the two weights of an input agree identically.
In that case either branch may serve as the reference. Under a
generic perturbation keep the common parameter and the chosen
quadratic root signs at each cut.
The strict necessary inequalities \eqref{OL:stab}, or their
mixed-sign counterparts, persist. The sums of the selected input
labels vary continuously modulo one and remain distinct.
The preceding counting argument uses only these necessary
inequalities; the perturbed tuples need not be realized by output gaps.

If $a=0<b_0$ on the positive line, the quadratic equation reduces
to $(M+N\eta)u-\eta=0$. Away from $M+N\eta=0$, its finite root
continues under a small positive perturbation of $a$ by the implicit
function theorem. Its sign is unchanged, and its weight and associated
tail label converge to the original ones. This proves the perturbation
assertion at a zero atom. This completes the upper bound, and the construction
of Section~\ref{sec:lower} with every $m_i=2$ proves equality.

\lead{One consequence for sums of free projections}
Let $P_1,\ldots,P_L$ be freely independent projections in a
unital $C^*$-algebra with a faithful tracial state $\tau$, and
assume $0<\tau(P_i)<1$. Then the spectrum of $\sum_i s_iP_i$
has at most $2L$ connected components for all real $s_i$.
Faithfulness identifies the spectrum with the support of the law.
Apply Theorem~\ref{OL:two} after omitting zero coefficients.
If all vanish, the spectrum is $\{0\}$. The bound is attained for
suitable traces and positive coefficients by translating the lower
point of each two-point law in Section~\ref{sec:lower} to zero.
For free multiplicative convolutions of $L$ positive two-point laws the maximal number of
support components is also $2L$. Products of $L$ free unitaries with
two-point laws in a faithful tracial $C^*$-probability space have
the same maximal number of spectral components.

\section{Finite convolutions on the real line}\label{sec:add}

For the additive convolution in Theorem~\ref{thm:add},
Section~\ref{sec:order} bounds the number of components
of $\supp\rho$. We now determine how many roots of $P_n$
lie in each component.

Each input gap label is a multiple of $1/n$ modulo one.
Hence Theorem~\ref{thm:labels} gives
$n\CDF_\rho(x)\in\mathbb Z$ whenever $x\notin\supp\rho$.
It remains to identify this integer with $N_{P_n}(x)$.

We first bound the discrepancy by one on $\R$ and then prove
that it vanishes outside $\supp\rho$.
We conclude by proving Corollary~\ref{cor:nonnegative}.

\subsection{Finite convolution and simple roots}\label{sec:pair}
For monic polynomials $p,q$ of common degree $m$, with roots
$a_1,\ldots,a_m$ and $b_1,\ldots,b_m$, recall the two permutation formulas:
\[
 \begin{split}
 (p\boxplus_m q)(x)&=\E_\pi\prod_{j=1}^m(x-a_j-b_{\pi(j)}),\\
 (p\boxtimes_m q)(x)&=\E_\pi\prod_{j=1}^m(x-a_jb_{\pi(j)}).
 \end{split}
\]
Here $\pi$ is a uniform permutation of $\{1,\ldots,m\}$. Both operations
are associative. Real-root preservation for addition and nonnegative-root
preservation for multiplication follow from
\cite[Theorems~1.3 and~1.6]{MSS}, respectively.
For circular multiplication we use the Grace--Szeg\H{o} theorem
(see \cite{Kab}). The signs in the permutation formulas give
the elementary root bounds
\[
 [\min_j a_j+\min_j b_j,\,
   \max_j a_j+\max_j b_j]
\]
for addition and
\[
 [(\min_j a_j)(\min_j b_j),\,
   (\max_j a_j)(\max_j b_j)]
\]
for multiplication of nonnegative inputs.
Zero roots in nonnegative inputs are allowed by continuity.

\lead{Simple roots}
For real addition \cite[Theorem~1.1]{F} and strictly positive
multiplication \cite[Propositions~3.1, 3.5]{F}, every multiple root of
a binary convolution arises from input roots of multiplicities
$r,s$ and has multiplicity $r+s-m$. Consequently, if one input has
maximum multiplicity at most two and the other has at least two
distinct roots, the output has only simple roots. If one input has
simple roots, the output remains so also when all roots of the other
input are equal, by translation or positive scaling.

\subsection{Pairing the roots under replication}\label{sec:pairing}
Let $P_m$ denote the finite additive convolution of degree-$m$
inputs $p_1,\ldots,p_L$, and $P_{2m}$ that of their squares.
In this subsection use the same notation for the binary nonnegative
product. The replication inequality is
\begin{equation}
                P_m(x)^2\ge P_{2m}(x)\qquad(x\in\R).                 \label{AC-eq-2}
\end{equation}
We use \cite[Theorem 1.4]{Yu} for any finite number of additive inputs and \cite[Theorem 1.6]{KSY} for the binary product. We do not assume \eqref{AC-eq-2} for a
product of three or more inputs. For products of three inputs with roots of
both signs, the inequality can fail \cite[Remark~1.5]{Yu}.

\lead{Claim}
For the ordered roots $\alpha_1\le\cdots\le\alpha_m$ of $P_m$ and
$\beta_1\le\cdots\le\beta_{2m}$ of $P_{2m}$,
\begin{equation}
             \beta_{2j-1}\le\alpha_j\le\beta_{2j}
                            \qquad(1\le j\le m).                      \label{AC-eq-3}
\end{equation}
For $m=1$ or a single input this is immediate. Otherwise first
take inputs with simple roots, strictly positive for the product.
Keep the first polynomial fixed. In each other input replace each
root $b$ by $ub$ for addition and by $1-u+ub$ for multiplication,
$0\le u\le1$. At $u=0$ these polynomials are $x^m$, respectively
$(x-1)^m$.

For $u>0$ the doubled output is simple by Section~\ref{sec:pair}, first applied
to $p_1^2$ and the moving second squared input, and then to successive
products or sums. The undoubled output is simple as well.
By \eqref{AC-eq-2}, each $\alpha_j$ lies in the union of the disjoint closed
intervals $[\beta_{2k-1},\beta_{2k}]$. By continuity of the ordered
roots, the index of its interval is locally constant for $u>0$,
even if the root touches an endpoint.
As $u\downarrow0$, the intervals collapse onto the distinct roots
of $p_1$, in order. This proves \eqref{AC-eq-3}. Approximation allows arbitrary
multiplicities and zero roots in the nonnegative case.

\lead{Iteration}
Now start from degree $n$. For $m=2^a n$, $a=0,1,\ldots$, use the
inputs $p_i^{m/n}$. Write $\mu_{P_m}$ for the empirical root measure.
\begin{equation}
 |N_{P_{2m}}(x)-2N_{P_m}(x)|\le1,\qquad
 \|\CDF_{\mu_{P_{2m}}}-\CDF_{\mu_{P_m}}\|_\infty\le\frac1{2m}.
                                                                    \label{AC-eq-4}
\end{equation}
The empirical inputs stay fixed, so weak convergence of finite
convolutions (\cite{F} for addition, \cite{AGP} for multiplication) gives the specified free law. The distribution
functions are uniformly Cauchy by \eqref{AC-eq-4}. Their right-continuous limit
agrees with the free distribution function at continuity points,
hence everywhere. The geometric sum proves \eqref{AC-eq-1}, including at atoms.
This also proves the discrepancy bound in Corollary~\ref{cor:nonnegative}.

For addition put
$D_m(x)=N_{P_m}(x)-mC_\rho(x)$.
At every gap point, Theorem~\ref{thm:labels}
and equations \eqref{AC-eq-1}, \eqref{AC-eq-4}
give
\[
 D_m(x)\in\{-1,0,1\},\qquad
 |D_{2m}(x)-2D_m(x)|\le1.
\]
Consequently $D_{2m}(x)=D_m(x)$ whenever
$D_m(x)\ne0$.
We use the first correction to the logarithmic potential to
show that such a discrepancy cannot persist on an open
subinterval of a gap.

\subsection{Additive subordination for empirical laws}\label{sec:analytic}
Write $F_i=F_{\mu_i}$ and $h_i(w)=F_i(w)-w$.
By iterating the additive subordination identities in
Section~\ref{sec:labels}, we have analytic maps $u_i$ on $\HH$
with $F=F_\rho$ and
\begin{equation}
 u_i=z+\sum_{j\ne i}h_j(u_j),\qquad
 F=z+\sum_jh_j(u_j)=F_i(u_i).                                       \label{AC-eq-5}
\end{equation}
Each $h_i$ is either a real constant or maps $\HH$ into $\HH$;
this follows from $\Im F_i(w)\ge\Im w$ by Cauchy--Schwarz.
Put
\[
 B_{ij}=\boldsymbol1_{i\ne j}h_j'(u_j).
\]
Writing $y_i=\Im u_i$ and $y=\Im z>0$, Schwarz--Pick gives
$|h_j'(u_j)|\le\Im h_j(u_j)/y_j$ (also true for a constant).
Let $|B|$ denote the entrywise absolute value matrix and
$\mathbf1_L=(1,\ldots,1)^t$. By \eqref{AC-eq-5},
$|B|(y_i)_i\le(y_i)_i-y\mathbf1_L$ entrywise.
In particular $|B|$ has spectral radius less than one.
With $\Tr$ the ordinary unnormalized matrix trace, we use the single-valued function
\begin{equation}
 \mathcal E(z)=-\tfrac12\log\det(I-B(z))
 =\frac12\sum_{k\ge1}\frac{\Tr(B(z)^k)}{k}.              \label{AC-eq-6}
\end{equation}
The series converges locally uniformly by the spectral bound and
fixes the branch without winding ambiguities.

\subsection{Gap labels and the analytic correction}\label{sec:branch}
Iterating the compactly supported case of the potential identity in
Section~\ref{sec:labels} gives
\begin{equation}
 \Phi_\rho(z)=\sum_i\Phi_{\mu_i}(u_i(z))-(L-1)\log F(z).              \label{AC-eq-7}
\end{equation}
On the real branch near positive infinity this is the additive case of
\cite[Eq.~(6.4)]{AJ}.

Let $x$ belong to an open gap of $\rho$ and first assume
$G_\rho(x)\ne0$. Then $F$ is real analytic near $x$ and $F'(x)>0$.
Iterating \cite[Proposition 4.3]{BBH}, as in Section~\ref{sec:labels},
all $u_i$ extend analytically to a neighborhood of $x$, where they
are real on the real axis and $u_i(x)\notin\supp\mu_i$. At each step
the common $F$ value is finite and nonzero.
Taking imaginary parts
in \eqref{AC-eq-7} gives
\begin{equation}
 \rho((x,\infty))=
 \sum_i \mu_i((u_i(x),\infty))-(L-1)\boldsymbol1_{F(x)<0}.            \label{AC-eq-8}
\end{equation}

\lead{No imaginary jump of the correction}
At the same regular real point, $u_i'=F'/F_i'>0$ and $B$ is
entrywise nonnegative. Differentiating \eqref{AC-eq-5} gives
$Bu'=u'-\mathbf1_L$. The weighted row-sum argument of
Section~\ref{sec:analytic} shows that $B$ has spectral radius less than
one. Hence the series in \eqref{AC-eq-6} extends holomorphically
across $x$ and is real on the neighboring real interval.

\lead{A determinant identity}
Near positive infinity, the matrix determinant lemma applied to
$I-B=\operatorname{diag}(1+h_i')-\mathbf1_L(h_i')_i^{\,t}$
gives
\begin{equation}
 \det(I-B)=\prod_i F_i'(u_i)
 \left(\sum_i\frac1{F_i'(u_i)}-(L-1)\right)
 =\frac{\prod_i F_i'(u_i)}{F'} .                                    \label{AC-eq-9}
\end{equation}
The last equality is \eqref{OL:stab} for addition.

\subsection{The first correction from infinitesimal distributions}\label{sec:firstcorrection}
Fix $M\ge1$ so that all input and output roots, uniformly over
repetitions, and $\supp\rho$ lie in $(-M,M)$.
For $m=2^a n$ put
\begin{equation}
 D_m(x)=N_{P_m}(x)-m\CDF_\rho(x),\qquad
 E_m(z)=\log P_m(z)-m\Phi_\rho(z)
       =\int_{-M}^{M}\frac{D_m(x)}{z-x}\,dx .                        \label{AC-eq-10}
\end{equation}
Here $\log P_m(z)=\sum_{P_m(\lambda)=0}\log(z-\lambda)$,
counting multiplicities and using arguments in $(0,\pi)$ for $z\in\HH$.
The last equality is integration by parts.
The integral gives the continuation of their difference to
$\C\setminus[-M,M]$, where \eqref{AC-eq-1} makes the functions
locally uniformly bounded. We prove
\begin{equation}
                     E_m(z)\longrightarrow\mathcal E(z)
                 \quad\text{locally uniformly on }\HH .              \label{AC-eq-11}
\end{equation}
Differentiating gives
$E_m'(z)=m(G_{\mu_{P_m}}(z)-G_\rho(z))$.
For a sequence of polynomials with limiting law $\sigma$, write
$K_\sigma$ for the formal Cauchy series of the first-order moment
correction, when it exists. The fixed-order moment expansions in
\cite[Proposition~4.1, Lemma~4.3 and Theorem~4.6]{APV} apply along
the subsequence $m=2^a n$: in each fixed order they are polynomial
identities and asymptotic expansions in $1/m$. The input empirical
laws are unchanged by repetition, so their first-order corrections
are zero.

Put
\[
 H_\sigma=\frac{G_\sigma'}{G_\sigma}
          -\frac{G_\sigma''}{2G_\sigma'}
         =-\frac{F_\sigma''}{2F_\sigma'}.
\]
For a binary sum $\sigma=A\boxplus B$ with subordination maps $u,v$,
\cite[Proposition~2.9 and Theorem~4.8]{APV} gives the output correction
\[
 K_\sigma=(K_A\circ u)u'+(K_B\circ v)v'+H_\sigma
              +\frac12\left(\frac{u''}{u'}+\frac{v''}{v'}\right).
\]
Whenever $F_\sigma=F_\tau\circ w$, the chain rule gives
$(H_\tau\circ w)w'=H_\sigma+w''/(2w')$.
Using this identity and the logarithmic derivative of a composition,
the binary formula iterates to
\begin{equation}
 K_\rho=(L-1)H_\rho+\frac12\sum_i\frac{u_i''}{u_i'} .
 \label{AC:infinitesimal}
\end{equation}
For an intermediate block of $r$ inputs,
write $v_i$ for its input subordination maps
and $w$ for the map from the output law to
the block law $\tau$. Thus $u_i=v_i\circ w$ and
\[
 \sum_{i\text{ in the block}}\frac{u_i''}{u_i'}
 =
 w'\sum_{i\text{ in the block}}
       \left(\frac{v_i''}{v_i'}\circ w\right)
 +r\frac{w''}{w'}.
\]
Together with
\[
 (H_\tau\circ w)w'
 =H_\rho+\frac{w''}{2w'},
\]
this gives \eqref{AC:infinitesimal} by induction.

All laws here are compactly supported. The reciprocals of their
Cauchy transforms have expansions $F_\sigma(z)=z+O(1)$ near infinity,
and the subordination maps are obtained there by locally inverting
$F_i$ at infinity. Thus the expression in \eqref{AC:infinitesimal}
is analytic near infinity and is the Laurent expansion of
\[
 \frac{d}{dz}\left[
 \frac12\sum_i\log u_i'-\frac{L-1}{2}\log F'
 \right].
\]
The function in brackets vanishes at infinity, and by
$u_i'=F'/F_i'(u_i)$ and \eqref{AC-eq-9} it equals $\mathcal E$
near infinity, with the logarithms normalized there.

To pass from the formal series to the analytic limit, take a
subsequence of $E_m$ converging locally uniformly on
$\C\setminus[-M,M]$, which is possible by the uniform bound and
Montel's theorem. The limit vanishes at infinity since
$|E_m(z)|\le 2M/(|z|-M)$ for $|z|>M$.
By integration on large circles, its derivative has Laurent
coefficients equal to the limits of the coefficients of $E_m'$.
These are precisely the coefficients of \eqref{AC:infinitesimal}.
The limit therefore agrees with $\mathcal E$ near infinity, and
then on $\HH$ by the identity theorem. Every subsequential limit
has this property, proving \eqref{AC-eq-11}.

\subsection{The first correction at the boundary}\label{sec:boundary}
From any subsequence extract a weak-* limit $D$ in $L^\infty([-M,M])$.
By \eqref{AC-eq-10}--\eqref{AC-eq-11},
\[
 \mathcal E(z)=\int_{-M}^M\frac{D(x)}{z-x}\,dx.
\]
By Section~\ref{sec:branch}, $\mathcal E$
extends holomorphically across each regular
gap subinterval and is real there. Thus $D=0$
almost everywhere there, since the negative imaginary part divided
by $\pi$ is the Poisson integral of $D$. This suffices without
taking any pointwise boundary limit of $E_m$.

\subsection{Exact separation}\label{sec:exactadd}
Suppose that $D_n$ is nonzero at some point of a gap.
By right continuity and the finiteness of the roots,
$D_n$ is identically $1$ or $-1$ on some open subinterval.
Since $G_\rho$ is strictly decreasing on the gap, we may
choose such an interval $I$ on which $G_\rho$ does not vanish.

By Section~\ref{sec:pairing},
\[
 D_{2^a n}(x)=D_n(x)
 \qquad(x\in I,\ a=0,1,\ldots).
\]
Every weak-* limit of these discrepancies therefore equals
the same nonzero constant almost everywhere on $I$.
This contradicts Section~\ref{sec:boundary}.

Consequently $D_n$ vanishes on every open gap. No root can lie there,
since it would give a jump. Taking the difference of the counts at two
gap points gives the count between them, so a separated component has
exactly its prescribed number of roots. This proves Theorem~\ref{thm:add}.

\lead{Individual root bounds from \eqref{AC-eq-1}}
Let $y_1\ge\cdots\ge y_n$ be the roots of $P_n$, with
multiplicities. Applying \eqref{AC-eq-1} to the distribution
function and its left limit at $y_i$ gives
\begin{equation}\label{AC:quantile}
 \rho((y_i,\infty))\le\frac{i}{n},\qquad
 \rho([y_i,\infty))\ge\frac{i-1}{n}.
\end{equation}
For repeated derivatives and the heat flow, analogous inequalities
are established in \cite[Theorems 1.1 and 4.1]{Schubr}, with strict inequalities
at non-atomic roots. For two additive inputs, \eqref{AC:quantile}
gives the inequalities of \cite[Conjecture 6.2]{Schubr}
when $\rho$ has no atom at $y_i$. At an atom the open and closed tails must be distinguished: for
$p=q=x^n$ the open tail is zero at every root, so the proposed
lower bound with an open tail fails for $i>1$.
The inequalities \eqref{AC:quantile} apply also to this case.
Since $C_\rho$ is constant on a gap, \eqref{AC:quantile} alone
does not exclude a root there.

\lead{The order of the bound}
If $\CDF_\rho$ is continuous, the empirical distribution function
has a jump of size at least $1/n$. Hence
$\sup_x|N_{P_n}(x)-n\CDF_\rho(x)|\ge1/2$. Examples in the additive problem
are supplied by two copies of the equally weighted law on $\{-1,1\}$
with $n$ even. For these identical two-point inputs,
$u=v=(z+F_\rho(z))/2$ and $F_\rho=u-1/u$.
Consequently $F_\rho^2=z^2-4$ with the branch at infinity, giving
the arcsine law. Thus the order in \eqref{AC-eq-1} cannot improve uniformly.

\begin{proof}[Proof of Corollary~\ref{cor:nonnegative}]
The discrepancy bound was proved in Section~\ref{sec:pairing}. First
suppose that all roots $b_j$ of $q$ are positive. Put
\[
 H_x(t)=p\boxplus_n\prod_{j=1}^n(t+x/b_j).
\]
The permutation formulas give $R_n(x)=(\prod_j b_j)H_x(0)$, as in the
reduction used for the extremal bound in \cite[Section 4]{KSY}.

Realize $\mu_p,\mu_q$ by bounded free nonnegative operators $A,B$
in a faithful tracial model. The law of $B^{1/2}AB^{1/2}$ is $\rho$.
For $x\notin\supp\rho$, the selfadjoint path
$B^{-s/2}(B^{1/2}AB^{1/2}-xI)B^{-s/2}$, $0\le s\le1$,
consists of invertible operators. The positive spectral projections
vary continuously in norm, and sufficiently close projections have
equal trace. The endpoint at $s=1$ is the invertible operator $A-xB^{-1}$.
Its law $\sigma_x$ therefore has $0\notin\supp\sigma_x$ and satisfies $\sigma_x((0,\infty))=\rho((x,\infty))$.
Freeness identifies $\sigma_x$ with the additive free convolution
associated with $H_x$. Theorem~\ref{thm:add} at $t=0$ therefore gives
\[
 H_x(0)\ne0,\qquad
 \operatorname{sgn}R_n(x)=(-1)^{n\sigma_x((0,\infty))}
                         =(-1)^{n\rho((x,\infty))}.
\]
Since $R_n$ is monic and real-rooted, its sign at $x$ is also
$(-1)^{n-N_{R_n}(x)}$. Thus $N_{R_n}(x)-n\CDF_\rho(x)$ is an even
integer of absolute value at most one, hence zero.

If $q$ has zero roots, replace it by $q(t-\varepsilon)$, and $B$ by
$B+\varepsilon I$. Since $\|(B+\varepsilon I)^{1/2}-B^{1/2}\|\le\sqrt{\varepsilon}$,
the operators $(B+\varepsilon I)^{1/2}A(B+\varepsilon I)^{1/2}$
converge in norm to $B^{1/2}AB^{1/2}$. As in Section~\ref{sec:lower},
norm convergence gives Hausdorff convergence of the supports.
Choose a neighborhood of $x$ whose closure is disjoint from the
limiting support. It is disjoint from the perturbed supports for
small $\varepsilon$, and hence from the perturbed finite roots by
the case $b_j>0$ just proved. Continuity of the ordered roots and weak
convergence of the free laws preserve the count identity at $x$.
Applied throughout gaps, this gives
support inclusion and the counts between gaps.
\end{proof}

\section{Finite products on the circle}\label{sec:circ}
The proof of Theorem~\ref{EC:main} uses
Theorem~\ref{EC:pos}.
We first give the algebraic formulation of its
coefficient functional.
For $d,L\ge1$ and $-1\le c\le1$, use the commutative algebra
\[
\R[\varepsilon_1,\ldots,\varepsilon_d]/
(\varepsilon_j^2-2c\varepsilon_j+1:1\le j\le d).
\]
The quadratic relation here differs from the relation
$\varepsilon_j^2=0$ in the square-free algebra of
\cite[Section~3]{Sinclair}.
Let $\Lambda$ be the linear functional extracting the constant
coefficient in the square-free monomial basis.
For a real list $b=(b_1,\ldots,b_d)$, define
\[
 \XX(b)=\frac1{d!}\sum_\pi\prod_j(1+b_{\pi(j)}\varepsilon_j),
 \qquad F=F(a_1,\ldots,a_L;c)=\Lambda\left(\prod_{i=1}^L\XX(a_i)\right),
\]
where the sum is over all permutations of $\{1,\ldots,d\}$.
In the one-generator algebra ($\varepsilon^2=2c\varepsilon-1$), put
\[
 K(y_1,\ldots,y_L)=\Lambda\left(\prod_i(1+\varepsilon y_i)\right).
\]
The constant coefficient factors over distinct generators, so
\[
 F=\E_\pi\prod_{j=1}^d K(a_{1,\pi_1(j)},\ldots,a_{L,\pi_L(j)}),
\]
where the permutations $\pi_i$ are independent and uniform.
For the centered lists in Theorem~\ref{EC:pos},
put $\delta_i=v_i/(1+v_i)$ and $T=\sum_i\delta_i$.
For two lists, $F=(d!)^{-1}\per((1-a_{1j}a_{2k})_{j,k=1}^d)$,
where $\per$ is the ordinary permanent, and $T\le1$ is equivalent to
$v_1v_2\le1$. If either variance is zero, $F=1$.
Otherwise this case also follows from
\cite[Theorem 1.2]{KSY}. Indeed, let $F_m(t)$ be this normalized permanent
with $m$ a positive multiple of $d$, each list repeated $m/d$
times, and the first multiplied by $t\ge0$.
Write $a_i^{(m)}$ for the repeated lists. Then
\[
 F_m(t)=\sum_{k=0}^m
 \frac{(-t)^k e_k(a_1^{(m)})e_k(a_2^{(m)})}{\binom mk}
 \longrightarrow (1-t^2v_1v_2)^{-1/2}
\]
locally uniformly for $t^2v_1v_2<1$. For fixed $k$ the coefficient limits
follow from $\prod_j(1+z a_{ij}^{(m)}/\sqrt m)\to\exp(-v_i z^2/2)$.
To justify summing them, centering and the arithmetic-geometric mean
inequality give $|\prod_j(1+z a_{ij}^{(m)})|^2\le(1+v_i|z|^2)^m$.
For $0<k<m$, apply Cauchy's estimate on
the circle of radius
\[
 r=\sqrt{\frac{k}{v_i(m-k)}}.
\]
Stirling's bounds then give
\[
 \frac{|e_k(a_i^{(m)})|}{\binom mk^{1/2}}
 \le C(k+1)^{1/4}v_i^{k/2}
\]
with an absolute constant $C$.
The endpoint cases follow directly.
For each $t$ with $t^2v_1v_2<1$, the positive uniform limit on
$[0,t]$ makes $F_{2^r m}$ positive there for all sufficiently large
$r$. Descend through $F_m^2\ge F_{2m}$: at each degree the
polynomial has no zero on $[0,t]$ and equals one at zero.
Thus $F_m(t)>0$ and
$F_m(t)\ge F_{2^r m}(t)^{1/2^r}\to1$.
By continuity,
$F_m(t)\ge1$ also when $t^2v_1v_2=1$.

We now apply Theorem~\ref{EC:pos} to prove Theorem~\ref{EC:main}.
Remove point-mass inputs by rotation. If at most one input remains,
the result is immediate. The remaining free subproducts are not point
masses, as noted in Section~\ref{sec:order}.
Fix $z^{-1}\notin\supp\rho$, $|z|=1$, and put
\[
 \beta=\beta_\rho(z),\qquad\eta=\eta_\rho(z),\qquad
 c=\Im\beta/|\beta|.
\]
Then $\Re\beta=1/2$ and $|c|<1$. Equation \eqref{OL:prod} and the
boundary continuation of Section~\ref{sec:order} give $u_i\in\T$
with $u_i^{-1}\notin\supp\mu_i$, $\beta_{\mu_i}(u_i)=\beta$ and
$\prod_i u_i=z\eta^{L-1}$. Write
\[
 (1-u_i\xi_{ij})^{-1}=\beta+\ii|\beta| a_{ij}.
\]
Since $\beta\sqrt\eta=\ii|\beta|$ with the determination of
Section~\ref{sec:ordcoord}, these entries are the values of $Z_i$.
Thus
\[
 v_i=\frac{V_{\mu_i}(u_i)}{|\beta|^2},
 \qquad w_i=\frac1{1+v_i}.
\]
By \eqref{OL:stab},
\[
 T=\sum_i\frac{v_i}{1+v_i}
  =\sum_i(1-w_i)=1-w_\rho<1.
\]
This verifies the variance bound in Theorem~\ref{EC:pos}.

Fix a position $j$ and permutations $\pi_i$. Write
$x_i=\xi_{i,\pi_i(j)}$ and $b_i=a_{i,\pi_i(j)}$.
Put $W_i=(1-u_ix_i)^{-1}=\beta+\ii|\beta|b_i$ and
$\zeta=\ii|\beta|/\beta$. Since $\prod_i u_i=z\eta^{L-1}$,
\[
(1-z\prod_i x_i)\prod_i W_i
=\prod_i W_i-\eta^{1-L}\prod_i(W_i-1)
=\beta^{L-1}\left(\beta\prod_i(1+\zeta b_i)
+\bar\beta\prod_i(1+\bar\zeta b_i)\right).
\]
The expression in parentheses is $K(b_1,\ldots,b_L)$:
$\zeta+\bar\zeta=2c$ and $\zeta\bar\zeta=1$, and evaluation at
$\zeta,\bar\zeta$ with weights $\beta,\bar\beta$ gives one on $1$
and zero on $\varepsilon$. Divide by $\prod_iW_i$ at each position
and multiply over $j$. The inverse factors give
\[
 \prod_{i,j}(1-u_i\xi_{i,\pi_i(j)})=\prod_i P_i(u_i).
\]
Averaging the products of $K$ over the independent permutations
gives $F$ by the product formula above. Hence
\begin{equation}\label{EC:factor}
 R(z)=\beta^{d(L-1)}\prod_i P_i(u_i)\, F .
\end{equation}
Theorem~\ref{EC:pos} excludes a root at this cut.
The derivation of \eqref{EC:factor} uses only
the relation $\prod_i u_i=z\eta^{L-1}$ and
the expressions for the entries $W_i$.
It therefore remains valid under any deformation
of the centered lists that preserves these relations.

Repeat each input entry $m$ times and write $R_d=R$, $\nu_d=\nu$,
and $R_{md},\nu_{md}$ for the polynomials and laws in the two degrees.
For $0\le s_0\le1$ replace the entries by $s_0a_{ij}$,
keeping $\beta,z,u_i$ fixed and recovering the input points by
\[
 u_i\xi_{ij}(s_0)=\frac{\beta+\ii|\beta|s_0a_{ij}-1}
                       {\beta+\ii|\beta|s_0a_{ij}}.
\]
Since $\Re\beta=1/2$, these points lie on the circle. Each $v_i$
becomes $s_0^2v_i$, so $\delta_i$ does not increase as the entries are
scaled down. Write $F_d$ and $F_{md}$ for the coefficient
functionals of the original and repeated lists.
By Theorem~\ref{EC:pos}, both coefficient
functionals are positive. Equation \eqref{EC:factor}
therefore gives nonzero evaluations and
\[
 \frac{R_{md}(z)}{R_d(z)^m}
 =\frac{F_{md}}{F_d^m}>0
\]
throughout the deformation. No assumption that
the ordinary free laws remain gapped is needed. Hence
\[
 \int\arg(1-z\xi)\,d(\nu_{md}-\nu_d)(\xi)
 \in\frac{2\pi}{md}\mathbb Z.
\]
The integral is continuous in $s_0$ since the evaluations are nonzero.
At $s_0=0$ each input point is $\eta/u_i$, so both outputs are concentrated
at $\eta/z$ and the integral is zero. It is therefore zero at $s_0=1$.
Kabluchko's weak convergence theorem
\cite[Proposition 2.17]{Kab} iterated for fixed $L$ gives
$\nu_{md}\Rightarrow\rho$. The integrand is bounded and its only
discontinuity is outside $\supp\rho$. This proves the phase equality.
Applying the angular identity \eqref{G-eq-6} to $\nu_d$ and $\rho$
at the two endpoints gives the arc count in Theorem~\ref{EC:main}.

\subsection{Transfer to real addition}\label{sec:tangent}
The exact gap assertion of Theorem~\ref{thm:add} also follows from
Theorem~\ref{EC:main}. We give this argument separately from the
discrepancy bound; it does not require replication on the real line.

Use the notation of Theorem~\ref{thm:add}, with $a_{ij}$ the roots
of $p_i$. Realize $\mu_i$ by bounded freely independent self-adjoint
operators $A_i$ in a tracial $W^*$-probability space with faithful trace,
and put $S=\sum_i A_i$, $U_s=\prod_i e^{\ii sA_i}$.
By the norm limit in Section~\ref{sec:lower}, the operators
$B_s=(\ii s)^{-1}\log U_s$ converge in norm to $S$, their spectra
converge in Hausdorff distance to $\supp\rho$, and their laws
converge weakly to $\rho$.

Let $Q_s$ be the monic finite free multiplicative convolution of
$\prod_{j=1}^n(x-e^{\ii s a_{ij}})$ for $1\le i\le L$.
Directly from
the permutation formulas,
\[
 (\ii s)^{-n}Q_s(1+\ii s x)
 =\E_\pi\prod_{j=1}^n
 \frac{1+\ii s x-e^{\ii s\sum_i a_{i,\pi_i(j)}}}{\ii s}
 \longrightarrow P_n(x)
\]
coefficientwise as $s\downarrow0$. By Theorem~\ref{EC:main}, every
root $\lambda$ of $Q_s$ belongs to the spectrum of $U_s$.
Its angle $b=s^{-1}\arg\lambda$ is thus a bounded real number
belonging to the spectrum of $B_s$. Since
$(\lambda-1)/(\ii s)=b+O(s)$ uniformly for these roots, the multiset of rescaled arguments converges to the root
multiset of $P_n$. Hausdorff
convergence of the spectra proves the support inclusion.

For $x\notin\supp\rho$, take $M>|x|$ large enough that the spectra
of $S$ and $B_s$ lie in $(-M,M)$ for all sufficiently small $s$.
By Hausdorff convergence, $x\notin\operatorname{spec}B_s$ for such $s$.
Take $s$ small enough also that $sM<\pi$. Thus both endpoints of the
arc $\{e^{\ii s y}:-M<y<x\}$ lie outside the support of the law of $U_s$. The arc count in Theorem~\ref{EC:main} identifies
the proportion of angles $b<x$ with the mass of $(-M,x)$ for
the law of $B_s$. Passing to the limit gives
$N_{P_n}(x)=n\CDF_\rho(x)$, since neither limiting measure has mass
at $x$. This proves the exact gap count in every fixed degree.
The global discrepancy estimate is still supplied by
Section~\ref{sec:pairing}.

\section{Positivity for the coefficient functional}\label{sec:positive}

In Section~\ref{sec:circ} we used the positivity of $F$ to
show that replication preserves the mean angle when the
circle is cut outside $\supp\rho$.
We now prove Theorem~\ref{EC:pos} by induction on the number
of lists.

\subsection{Reduction to two values and one-entry correction}\label{sec:ecpair}
The case $d=1$ is immediate. In fixed degree $d\ge2$ it
suffices to prove Theorem~\ref{EC:pos} for lists taking at most
two values. With the first two moments of each list fixed,
the admissible lists form a compact set. Choose a minimizer
of $F$ for which $\sum_{i,k}a_{ik}^3$ is maximal. If one list
contains three distinct entries, their product can be varied
in both directions while their sum and sum of pairwise products
remain fixed: the three roots of the corresponding cubic remain
real and distinct under a sufficiently small change of its constant
term. By symmetry and multiaffinity, $F$ is affine in the product
of the three entries. Minimality forces it to be constant under
this variation. But the sum of their cubes increases in one
direction, by Newton's identities. This contradicts the choice
of the minimizer. A constant centered list may be deleted.

For a nonconstant centered two-valued list $a$ with values $u>0>l$, set
\[
 v=\frac1d\sum_{k=1}^d a_k^2=-ul,\qquad r(a)=\frac{u+l+c(1-v)}{1+v},\qquad
 g(a)=r(a)-c=\frac{u+l+2cul}{1-ul}.
\]
For two such lists $a_i,a_j$ write $r_i=r(a_i)$ and $r_j=r(a_j)$.
\begin{lemma}[Correction of one entry]\label{EC:corr}
Let $a_i,a_j$ be nonconstant centered two-valued lists.
If $\delta_i+\delta_j\le1$, the constant coefficient
\[
P=\Lambda(\XX(a_i)\XX(a_j))
\]
satisfies $P\ge1$.
If $\delta_i+\delta_j<1$, put
$W=(\delta_i+\delta_j)/(1-\delta_i-\delta_j)$.
There exist a real list $b$ and $M>0$ such that
\[
 \XX(a_i)\XX(a_j)=P\XX(b),\qquad S=\sum b_k=-M(r_i+r_j).
\]
Let $b_*$ be a smallest entry of $b$ if $S<0$, a largest entry if
$S>0$, and any entry if $S=0$. Replace this entry by $b_*-S$ to obtain
$b^\circ$. Then $b^\circ$ is centered and $\sum_k(b_k^\circ)^2\le dW$.
Moreover $\min b\le g(a_i),g(a_j)\le\max b$.
\end{lemma}
Sections~\ref{sec:ecdiff}--\ref{sec:eccorrection} prove the lemma without using Theorem~\ref{EC:pos}.

\lead{Real stability}
Setting $a_{ij}=y_i$ in the product formula of Section~\ref{sec:circ}
gives $F=K(y)^d$. By symmetry and multiaffinity, $F$ is the separate
polarization of $K(y)^d$ in the variables $y_i$, with $d$ entries
for each variable.
For $|c|<1$, put $\zeta=c+\ii\sqrt{1-c^2}$. Then
\[
K(y)=
\frac{\zeta\prod_i(1+\bar\zeta y_i)
-\bar\zeta\prod_i(1+\zeta y_i)}
{\zeta-\bar\zeta}.
\]
If $\Im y_i>0$ for every $i$, the two terms in the numerator
have different absolute values, since
$|1+\zeta y_i|<|1+\bar\zeta y_i|$.
Thus $K(y)^d$ is real stable: it does not vanish when every variable
is in $\HH$.
Polarization preserves stability \cite[Proposition~3.4]{MSS}
(after rotation of the half-plane and successive polarization
in each variable), so $F$ is real stable. The cases $c=\pm1$
follow by taking limits, since $F(0)=1$.

Every bivariate restriction obtained by fixing the other variables
at real values is stable or identically zero. For the restriction
$A+Bx+Cy+Dxy$ the half-plane test gives
$F_xF_y-FF_{xy}=BC-AD\ge0$. At a real zero of $F$, it follows
that $F_xF_y\ge0$. Hence any two nonzero first partial derivatives
have the same sign.

\subsection{Excluding zeros by a simultaneous variation}\label{sec:ecflow}
We induct on $L$ at fixed $d$, for all centered lists with $T\le1$
and all $c\in[-1,1]$.
The case $L=1$ is immediate, and the case $L=2$
was proved in the two-list argument at the start
of Section~\ref{sec:circ}.
Consider $L\ge3$ nonconstant centered two-valued lists with $T\le1$.
Every pair satisfies $\delta_i+\delta_j<1$.
Lemma~\ref{EC:corr} gives a centered $b^\circ$ with
\[
 \frac{v(b^\circ)}{1+v(b^\circ)}
 \le\frac{W}{1+W}=\delta_i+\delta_j,\qquad
 v(b^\circ)=d^{-1}\sum_k(b^\circ_k)^2.
\]
The replacement preserves $T\le1$ and reduces the number of lists by one.
If $r_i+r_j=0$, no correction is needed, and the factorization
and induction give $F>0$.
By the two-value reduction, a nonpositive value gives one for lists
taking at most two values, with the same variances. Delete any zero
lists by induction. Scaling all entries from zero at fixed $c$ keeps
$T\le1$ and yields a zero of $F$. At such a zero all pair sums are nonzero.

Write $D_c(x)=1+2cx+x^2$ and
\[
 C=\Lambda\left[\left(\sum_{k=1}^d \varepsilon_k\right)\prod_i\XX(a_i)\right].
\]
For every input list $a_i$, whether centered or not,
\begin{equation}\label{EC:angular}
 \sum_{k=1}^d D_c(a_{ik})\partial_{a_{ik}}F
 -\left(\sum_{k=1}^d a_{ik}\right)F=C.
\end{equation}
Indeed $D_c(x)\varepsilon-x(1+x\varepsilon)=\varepsilon(1+x\varepsilon)$.
By Lemma~\ref{EC:corr}, merging $a_i,a_j$ gives
\[
 F(a_1,\ldots,a_L;c)
 =P F\bigl(b,(a_\ell)_{\ell\notin\{i,j\}};c\bigr).
\]
The same factorization holds for $C$.

At a zero, the correction changes one entry by $-S=M(r_i+r_j)$.
By induction, the merged polynomial after the correction is
strictly positive, whereas its value before it is zero.
Since the polynomial is affine in that entry, the corresponding
partial derivative of the merged functional has sign
$\operatorname{sgn}(r_i+r_j)$. All its nonzero derivatives in that
list have the same sign. By \eqref{EC:angular}, $C$ has this sign if
$C\ne0$. For $|c|<1$ every weight is positive, so $C\ne0$.
For $c=\pm1$, it is enough to find one pair
for which $D_c(b_*)>0$. The corresponding
derivative is nonzero, and the common sign
of the other nonzero derivatives then gives $C\ne0$.
If $c(r_i+r_j)<0$ for some pair, then $cS>0$.
By the choice of $b_*$, $cb_*>0$, so $D_c(b_*)>0$.
Otherwise every pair sum has the sign of $c$. At most one $r_i$
is zero. Choose two nonzero $r_i,r_j$. Since
$(1+cu)(1+cl)=c(1+v)r(a)$, neither list has an entry $-c$.
Evaluating the factorization at $\varepsilon_k=c$ for all $k$ gives
\[
 P\prod_k(1+cb_k)=\prod_k(1+ca_{ik})(1+ca_{jk})\ne0.
\]
Hence $D_c(b_*)>0$. In all cases
\begin{equation}\label{EC:sign}
 C\ne0,\qquad \operatorname{sgn}(r_i+r_j)=\operatorname{sgn}C
 \quad\text{for every pair at a zero.}
\end{equation}

\lead{A simultaneous variation}
Write $a_i=A_iX_i$, where $A_i>0$ and $X_i$ is a fixed
centered two-valued list of variance one. Then $v_i=A_i^2$
and $X_i^2=1+\alpha_i X_i$ entrywise, where $\alpha_i$ is
the sum of the two values of $X_i$. Let $c(\theta)$ and $A_i(\theta)$
solve the following equations, with dots denoting derivatives in $\theta$:
\[
 \dot c=1-c^2,\qquad
 \dot A_i=A_i r_i,\qquad r_i=\frac{A_i\alpha_i+c(1-A_i^2)}{1+A_i^2}.
\]
These equations have global solutions with $|c|\le1$, $A_i>0$,
since $|r_i|\le1+|\alpha_i|/2$. Each entry $a$ of $a_i$ satisfies
$a^2=v_i+A_i\alpha_i a$, so
$\dot a=(1-\delta_i)D_c(a)-(1+ca)$.

Set $\Psi=(1-T)\prod_i(1+v_i)$. The two differential identities needed are
\begin{align}
 \dot F&=(1-T)C,\label{EC:flow}\\
 \dot\Psi&=-2\prod_i(1+v_i)\sum_{i<j}\delta_i\delta_j(r_i+r_j).\label{EC:psi}
\end{align}
To see the first, put $p_k=\Lambda(\varepsilon^k)$.
The recurrence $p_{k+2}=2cp_{k+1}-p_k$, $p_0=1$, $p_1=0$, gives
$(1-c^2)p_k'=(1-k)p_{k+1}+kcp_k$, where the prime denotes differentiation
with respect to $c$. Thus
\[
 (1-c^2)\partial_c K(y)=\sum_i(1+cy_i)\partial_{y_i}K(y)
 -(L-1)\Lambda\left(\varepsilon\prod_i(1+\varepsilon y_i)\right).
\]
Indeed the coefficient of a square-free monomial of degree $k$ on
each side is $(1-k)p_{k+1}+kcp_k$. The product rule applied to the
product formula for $F$ in Section~\ref{sec:circ} gives
\[
 (1-c^2)\partial_c F
 =\sum_{i,k}(1+ca_{ik})\partial_{a_{ik}}F-(L-1)C.
\]
By centering and \eqref{EC:angular},
\[
 \dot F
 =\sum_i(1-\delta_i)C-(L-1)C
 =(1-T)C.
\]
Using $\dot v_i=2v_i r_i$ and
$\dot\delta_i=2\delta_i(1-\delta_i)r_i$, we obtain
\[
 \begin{aligned}
 \frac{\dot\Psi}{2\prod_i(1+v_i)}
 &=(1-T)\sum_i\delta_i r_i
   -\sum_i\delta_i(1-\delta_i)r_i\\
 &=-\sum_{i<j}\delta_i\delta_j(r_i+r_j).
 \end{aligned}
\]

Suppose $F=0$ at $\theta=0$. Changing all $a_i,c$ to $-a_i,-c$
preserves $F$ and reverses $C$, so we may assume $C(0)>0$.
By \eqref{EC:sign}, all pair sums $r_i+r_j$ are positive there.
For small negative time these sums and $C$ remain positive.
Equation \eqref{EC:psi} gives $\dot\Psi<0$, so $\Psi>0$ and $T<1$
at such times, even if $T(0)=1$. Integrating \eqref{EC:flow}
backwards from $F(0)=0$ gives $F<0$ just before $\theta=0$.

First take $|c(0)|<1$. Let $(\theta_*,0)$
be the maximal interval on which $F<0$
and every pair sum $r_i+r_j$ is positive.
On this interval $\Psi$ increases backwards,
so $T<1$.

If $\theta_*>-\infty$, then $T<1$ also at
$\theta_*$ since $\Psi$ stays bounded away from zero.
A vanishing pair sum would give $F>0$ by the
merging argument, contrary to continuity.
Otherwise $F(\theta_*)=0$, and
\eqref{EC:sign}--\eqref{EC:flow} give
$\dot F(\theta_*)>0$, contrary to $F<0$
immediately to its right.

Thus $\theta_*=-\infty$. All $A_i$ are bounded on this half-line. Otherwise some $A_i$ tends to infinity along a subsequence and every other $A_j$ tends to zero, by $T<1$. Since $c$ tends to $-1$, two of these other lists give $r_j+r_k\to-2$, impossible.

Since
\[
 \Psi=1-\sum_{|J|\ge2}(|J|-1)\prod_{i\in J} v_i\le1,
\]
equation \eqref{EC:psi} and $\prod_i(1+v_i)\ge1$ give,
for every fixed $\theta_1<0$,
\[
 2\int_{-\infty}^{\theta_1}
 \sum_{i<j}\delta_i\delta_j(r_i+r_j)\,d\theta
 \le 1-\Psi(\theta_1).
\]
The nonnegative integrand therefore tends to zero
along a sequence of times tending to $-\infty$.
Take a convergent subsequence of the data. For any fixed $\theta_1<0$,
the values of $\Psi$ at earlier times are at least $\Psi(\theta_1)>0$.
Thus the limit has $\Psi>0$ and $F\le0$. If a limiting list is
identically zero, delete it and apply the induction hypothesis.
If every limiting list is nonzero, then
every $\delta_i>0$ and every limiting pair sum is nonnegative.
Hence all pair sums vanish, contradicting $F\le0$ by the merging
observation above. This proves positivity for $|c|<1$.

By continuity $F\ge0$ also holds at $c=\pm1$. If equality occurred
there, the short negative-time argument above, with $c$ constant,
would give $F<0$ on the closed domain, a contradiction. This completes
the induction and proves Theorem~\ref{EC:pos} subject to Lemma~\ref{EC:corr}.

\subsection{Two-list differential identities}\label{sec:ecdiff}

We now prove Lemma~\ref{EC:corr}.
For $\delta_i+\delta_j<1$, replacing $b_*$ by $b_*-S$
centers the list $b$ and gives
\[
 \sum_k(b_k^\circ)^2
 =\sum_k b_k^2+S^2-2Sb_*.
\]
We need to show that this quantity is at most $dW$.

We compute $S$ and $\sum_k b_k^2$ from the derivatives
of a permanent. Sections~\ref{sec:ecdiff}--\ref{sec:eccurv}
establish the differential identities and the curvature
bound needed for this estimate.
To control the term $-2Sb_*$, we use a matrix representation
in Section~\ref{sec:eccorrection} to prove that
\[
 \min b\le g(a_i),g(a_j)\le\max b.
\]

Write the two lists in Lemma~\ref{EC:corr} as $AX$ and $-BY$,
respectively, where $A,B>0$ and $X,Y$ are centered two-valued
lists of variance one. Put $s=AB$. The positive values of $X,Y$
are $x_+=\sqrt{(d-j)/j}$ and $y_+=\sqrt{(d-k)/k}$, with respective
multiplicities $j,k\in\{1,\ldots,d-1\}$. Their negative values are
$x_-=-1/x_+$ and $y_-=-1/y_+$.
Set $\alpha=x_++x_-$, $\gamma=y_++y_-$, so
$X^2=1+\alpha X$, $Y^2=1+\gamma Y$ entrywise. Put
\[
 \Phi(x,y,s)=\frac1{d!}\per\big((1+xX_u+yY_v+sX_uY_v)_{u,v=1}^d\big),\qquad P(s)=\Phi(0,0,s).
\]
Thus $P(s)$ is the constant coefficient in Lemma~\ref{EC:corr}.
For the differential identities take $0<s<1$. Use
\[
 \begin{gathered}
 p=s^2,\quad t=1-p,\quad h=s\alpha\gamma,\quad
 u_x=s(s\gamma-\alpha)/t,\quad u_y=s(s\alpha-\gamma)/t,\\
 J=P''+2P'/(st).
 \end{gathered}
\]
For each permutation $\pi$, multiply its product by
$\sum_r X_r=0$. In the summand indexed by $r$, expand
\[
\begin{aligned}
&X_r(1+xX_r+yY_{\pi(r)}+sX_rY_{\pi(r)})\\
&\qquad=x+(1+\alpha x)X_r+sY_{\pi(r)}
 +(y+\alpha s)X_rY_{\pi(r)}.
\end{aligned}
\]
Averaging over the permutations gives the identity below,
since the sum of the products with one factor omitted is
$d\Phi-x\Phi_x-y\Phi_y-s\Phi_s$. Hence
\[
 (1+\alpha x-x^2)\Phi_x+(s-xy)\Phi_y
       =-dx\Phi-(y+\alpha s-xs)\Phi_s.
\]
Interchanging $(x,X,\alpha)$ with $(y,Y,\gamma)$ gives the second
equation. Set $x=0$ in both and eliminate $\Phi_x$ to obtain
$(t+\gamma y-y^2)\Phi_y=s(s\alpha-\gamma+2y)\Phi_s-dy\Phi$.
Evaluating the equations at $(0,0,s)$ gives the first derivatives.
Differentiating the eliminated equation in $y$ and $s$ gives
$\Phi_{yy}$ and $\Phi_{sy}$; differentiating the first equation in
$y$ gives $\Phi_{xy}+s\Phi_{yy}=-P'-\alpha s\Phi_{sy}$.
Thus, with all partial derivatives evaluated at $(0,0,s)$,
\begin{align*}
 \Phi_x&=u_xP',&\Phi_y&=u_yP',\\
 \Phi_{yy}&=u_y^2J+(2sP'-dP)/t,&
 \Phi_{sy}&=u_yJ+\gamma P'/t,\\
 \Phi_{xy}&=u_xu_yJ+(dsP-(h+1+p)P')/t .
\end{align*}
The remaining $xx,sx$ identities follow by exchanging $(x,X,\alpha)$
with $(y,Y,\gamma)$. For the remaining equation, define
\[
B(z_1,\ldots,z_d)
=\frac1{d!}\sum_\pi\prod_{r=1}^d(1+z_rY_{\pi(r)}).
\]
Then $\Phi(0,y,s)=B(y+sX_1,\ldots,y+sX_d)$. By symmetry and multiaffinity,
\[
B_i-B_j=(z_j-z_i)B_{ij},
\]
where the subscripts denote partial derivatives.
At $z_r=y+sX_r$, multiply this identity by $X_i-X_j$
and sum over ordered pairs. Using $\sum_iX_i=0$ and
$X_i^2=1+\alpha X_i$ gives
\[
d\Phi_s=s(\Phi_{ss}-\alpha\Phi_{sy}-\Phi_{yy})
\qquad (x=0).
\]
At $y=0$ this gives $dP'=s(\Phi_{ss}-\alpha\Phi_{sy}-\Phi_{yy})$.
Set $D=1+u_xu_y/s$ and $H=dt+2+2p+h$.
Substitute $P''=J-2P'/(st)$ and the displayed partial derivatives.
The coefficient of $J$ is $1-\alpha u_y-u_y^2=1+u_xu_y/s=D$.
Thus
\begin{equation}\label{EC:ode}
 D J=\frac{H P'-dsP}{st}.
\end{equation}
Direct expansion gives the following useful forms.
\begin{align}
 D&=1+\frac{h}{(1+s)^2}-\frac{p(\alpha-\gamma)^2}{t^2}
   =1+\frac{h}{(1-s)^2}-\frac{p(\alpha+\gamma)^2}{t^2},\label{EC:D}\\
 stD'&=2(1+p)D-2(1+p)-h.\nonumber
\end{align}
The product of the four entries $1+sx_\epsilon y_{\epsilon'}$,
$\epsilon,\epsilon'\in\{+,-\}$, is $t^2D$. The two off-diagonal
entries are $1-s x_+/y_+$ and $1-s y_+/x_+$.
If $j=k$, both off-diagonal entries are
$1-s$, and $D>0$ on $(0,1)$.
If $j\ne k$, exactly one of these entries
vanishes in $(0,1)$. Hence $D$ has exactly
one zero there, which is simple and has
negative derivative.

\subsection{Bounds on the logarithmic derivative}\label{sec:eclog}
The two-list argument in Section~\ref{sec:circ} gives
$P(s)\ge1$ for $0\le s\le1$. For $0<s<1$, put
$L_P=P'/P$ and $U=tL_P/s$.
We prove that $L_P>0$ and
\begin{equation}\label{EC:U}
 U\le 1+1/s\quad(D>0),\qquad U<1\quad(D\le0).
\end{equation}
By the four-entry product above, all four entries are positive
where $D>0$. Give each permutation $\pi$ probability
\[
\frac{\prod_{r=1}^d(1+sX_rY_{\pi(r)})}{d!P(s)}.
\]
Let $N$ be the number of matches between the positive
entries of $X$ and $Y$. Introduce the reference table
\[
 \begin{pmatrix}a&b\\g&e\end{pmatrix}
 =\frac1d\begin{pmatrix}j\\d-j\end{pmatrix}(k,d-k)+sM_0
 \begin{pmatrix}1&-1\\-1&1\end{pmatrix},
 \qquad M_0=\sqrt{j(d-j)k(d-k)}/d.
\]
The reference table has row sums $j,d-j$ and column sums $k,d-k$.
For a permutation with $N$ positive-positive matches the actual table is
\[
 \begin{pmatrix}N&j-N\\k-N&d-j-k+N\end{pmatrix}
 =\begin{pmatrix}a&b\\g&e\end{pmatrix}
 +(N-a)\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Let $V_0^{-1}=1/a+1/b+1/g+1/e$, $\rho_0=ae/(bg)>1$ (since
$ae-bg=dsM_0>0$), and $\Delta=\E N-a$.
Each reference entry is the corresponding independent count times
$1+sx_\epsilon y_{\epsilon'}$. The logarithmic derivatives of the four
matrix entries are $M_0/a,-M_0/b,-M_0/g,M_0/e$, respectively.
The logarithmic derivative of the unnormalized
weight of a permutation is
\[
 M_0\left(\frac{N}{a}-\frac{j-N}{b}-\frac{k-N}{g}
             +\frac{d-j-k+N}{e}\right)=\frac{M_0(N-a)}{V_0}.
\]
Hence $L_P=M_0\Delta/V_0$. Counting matchings gives
\[
 \Pr(N=m)\ \propto\ \binom{k}{m}\binom{d-k}{j-m}\rho_0^m.
\]
Taking ratios of consecutive probabilities gives
\[
 \begin{aligned}
 &m(d-j-k+m)\Pr(N=m)\\
 &\qquad=\rho_0(j-m+1)(k-m+1)\Pr(N=m-1).
 \end{aligned}
\]
Summing over the possible values gives
\[
 \E[N(d-j-k+N)]=\rho_0\E[(j-N)(k-N)].
\]
Expanding about $a$ and using $ae=\rho_0 bg$ gives
\[
 \E(N-a)^2=K\Delta,\qquad
 K=\frac{\rho_0(b+g)+a+e}{\rho_0-1}=\frac{M_0t}{s}.
\]
For the last equality, $ae-bg=dsM_0$ and
$abg+abe+age+bge=dM_0^2t$. There are at least two possible counts,
so $\Delta>0$.

Assume $j\le k$ so $b\le g$. For $B=j-N$, write $p_m=\Pr(B=m)$. On the support, the ratios
\[
\kappa_m=\frac{(m+1)p_{m+1}}{p_m}
=\frac{(j-m)(d-k-m)}{\rho_0(k-j+m+1)}
\]
are decreasing on the support, with $\kappa_m=0$ at its largest
point. Hence $\operatorname{Cov}(B,\kappa_B)\le0$. Since
\[
\E \kappa_B=\E B,\qquad \E(B\kappa_B)=\E[B(B-1)],
\]
we obtain $\operatorname{Var}(B)\le\E B$, that is,
$\Delta(K-\Delta)\le b-\Delta$.
Since $\Delta\le b$ and $K\ge b+g$, we have $K-\Delta\ge g\ge b$.
The inequality $\Delta(K-\Delta)\le b-\Delta$ forces
$\Delta<1$, and then $K\Delta\le b-\Delta+\Delta^2\le b$.
Using the row and column sums of the reference table and
$ae-bg=dsM_0$, we obtain
\[
 s=\frac{ae-bg}{\sqrt{(a+b)(a+g)(e+b)(e+g)}}\le\frac{ae}{(a+b)(e+b)}.
\]
It follows that
\[
 U=K\Delta/V_0\le b/V_0
 =1+b/a+b/g+b/e\le2+b/a+b/e\le1+1/s.
\]

At a zero of $D$ in $(0,1)$, equation \eqref{EC:D} gives
\[
H-dt=2+2p+h=-stD'>0.
\]
Equation \eqref{EC:ode} gives $P'>0$ and $U=dt/H<1$.
If $P'$ first vanished after this zero of $D$, then $D<0$,
$P>0$ and $P''\le0$ at that point. But \eqref{EC:ode}
would give $P''=-dP/(tD)>0$, a contradiction. Thus $P'>0$ throughout. On $D<0$,
\[
 stU'/U=(H-dt/U)/D-3-p-pU .
\]
At $U=1$ and $D<0$, equation \eqref{EC:D}
gives
\[
 H-dt
 =(1-s)^2D+(1+s)^2
 +\frac{p(\alpha+\gamma)^2}{(1+s)^2}.
\]
Thus
\[
 \frac{H-dt}{D}<(1-s)^2,
 \qquad
 stU'<(1-s)^2-3-2p<0.
\]
This excludes a first crossing and proves \eqref{EC:U}.

\subsection{A curvature inequality}\label{sec:eccurv}

The following estimate is used in the proof of
Lemma~\ref{EC:corr} to bound the sum of squares
after the one-entry correction.

\begin{lemma}\label{EC:curv}
For centered two-valued lists $X,Y$ of variance one as in
Section~\ref{sec:ecdiff}, and $0<s<1$,
\[
 B_2:=J/P-2L_P^2 > \frac{3}{2(1+s)^2}U.
\]
\end{lemma}
\begin{proof}
Use $f=\tfrac32(1-s)^2$ and set
\[
 G=t^2 B_2-fU,\qquad Q=HU-dt-DU(2pU+f).
\]
Then \eqref{EC:ode} gives $Q=DG$ and $stU'=U(pU-3-p+f)+G$. At any point where $Q=0$, differentiation gives
\begin{align}
stQ'={}&-dtA-2t^2U+DUB \notag\\
&+\bigl(H-D(4pU+f)\bigr)G,\label{EC:cross}\\
A={}&2pU^2+(1-2p+f)U+2-2f,\notag\\
B={}&2p^2U^2+2pfU+\tfrac34(1-s)^4.\notag
\end{align}
To obtain \eqref{EC:cross}, differentiate $Q$ using
$stH'=2(2-d)pt+th$, \eqref{EC:D}, and $stp'=2pt$.
Then substitute $H=dt/U+D(2pU+f)$, which follows from
$Q=0$, and $h=H-dt-2-2p$.

We prove that $DUB<dtA$ at every zero of $Q$.
The formulas for the two values in Section~\ref{sec:ecdiff}
give $|\alpha|,|\gamma|\le(d-2)/\sqrt{d-1}$, hence
$D\le1+(d-2)s/(1+s)^2\le d/2$.

\lead{Small $s$, $0<s\le1/5$}
At a zero of $Q$ with $D\ge0$, we have
$dt/U=H-D(2pU+f)\le H\le dt+2+2p+(d-2)s\le2d$.
For $D<0$ use $U<1$ and $-D\le(d-2)s/(1-s)^2$.
The latter bound follows from \eqref{EC:D} using
$|\alpha-\gamma|^2\le4(d-2)$. At a zero of $Q$,
\[
 \begin{split}
 \frac{dt}{U}&=H-D(2pU+f)\\
 &\le dt+2+2p+(d-2)s\left(1+\frac{2p+f}{(1-s)^2}\right)\le2d.
 \end{split}
\]
The last inequality uses $s(1+(2p+f)/(1-s)^2)\le1+p$ on this interval.
Consequently $U\ge t/2$ at a zero of $Q$, and
\[
 A/U\ge1-2p+f-4(f-1)_+/t\ge1/2.
\]
When $f>1$, multiplying the difference from $1/2$ by $t$ gives
$s(s^3+6s^2-17s+18)/2>0$. For $f\le1$ the bound is immediate.
By \eqref{EC:U},
\[
 B\le\tfrac34+\tfrac72s^2-2s^3+\tfrac{23}{4}s^4<t.
\]
Indeed dropping the negative term gives at most $0.9$, whereas $t\ge0.96$. Thus $DU B<dt A$.

\lead{The bound $U<1$ at zeros of $Q$ for $s>1/5$}
At any zero of $Q$ with $D>0$, \eqref{EC:D} gives
\begin{equation}\label{EC:test}
 0=Q/U\ \ge\ dt(1-1/U)+(1-s)^2
       +D\big((1+s)^2-2pU-f\big).
\end{equation}
If $U\ge1$ and $s>1/5$, the last parenthesis is at least
$t-f>0$ by \eqref{EC:U}, a contradiction. For $D\le0$ use
\eqref{EC:U} directly. Hence $U<1$ at every remaining zero of $Q$.

\lead{Intermediate range, $1/5<s\le1/2$}
Here $f<1$ and $A/U\ge 1-2p+f\ge7/8$. Moreover
\[
 B\le \tfrac18+\tfrac{3}{16}+\tfrac34(4/5)^4<\tfrac34,
\]
using $2pf=3s^2(1-s)^2$. With $D\le d/2$ and $t\ge3/4$ this again implies $DU B<dt A$.

\lead{Large $s$, $1/2<s<1$}
We have $A\ge2-2f-1/8\ge9/8$, since $(2p-1-f)_+^2/(8p)\le1/8$.
Only $D>0$ requires attention. Then
\[
 B\le 2s^4+3s^2(1-s)^2+\tfrac34(1-s)^4\le2s^2
 \le(1+s)^2-2pU-f .
\]
The middle inequality follows by bounding the last two terms by
$\tfrac{15}{4}s^2(1-s)^2\le 2s^2(1-s^2)$. The last follows from
$(1-s)(1+3s)\ge f$. By \eqref{EC:test}, $D U B\le dt(1-U)<dt A$.

\lead{Crossing directions}
At a zero of $D$, $Q'=D'G$, so \eqref{EC:cross} gives
\[
 (stD'-H)G=-dtA-2t^2U+DUB<0.
\]
Since $D'<0$ and $H>dt$, we have $stD'-H<0$ and hence $G>0$ there.
At a zero of $G$ with $D\ne0$, $Q'=DG'$ gives
\[
 stDG'=-dtA-2t^2U+DUB<0.
\]
Thus $G'<0$ at zeros where $D>0$, and $G'>0$ at zeros where $D<0$.
If $D$ vanishes at $s_0\in(0,1)$, then $G(s_0)>0$.
On $(0,s_0)$, every zero of $G$ has negative derivative,
so $G$ cannot pass from a nonpositive value to a positive
one. On $(s_0,1)$, every zero has positive derivative,
so $G$ cannot pass from a positive value to a nonpositive
one. Thus $G>0$ throughout $(0,1)$.

If $D$ has no zero in $(0,1)$, then $j=k$
and $D>0$ by Section~\ref{sec:ecdiff}.
As $s\uparrow1$, $D$ stays bounded. Every permutation that fails to preserve the two sign
classes contains at least two factors $1-s$, so its contribution
and first derivative vanish at $s=1$.
\[
L_P(1)=j\frac{x_+^2}{1+x_+^2}
 +(d-j)\frac{x_-^2}{1+x_-^2}=\frac{2j(d-j)}d.
\] Since $H(1)=4+\alpha^2=d^2/(j(d-j))$ and $U/t=L_P/s$, we obtain
\[
 \frac{Q}{dt}\longrightarrow\frac{H(1)L_P(1)}d-1=1.
\]
Thus $G$ is positive near the right endpoint. The crossing direction
proves positivity on the interval.
\end{proof}
\subsection{Proof of the one-entry correction}\label{sec:eccorrection}
Keep the notation of Section~\ref{sec:ecdiff}. The condition
$\delta_i+\delta_j\le1$ is equivalent to $s\le1$.
The two-list argument in Section~\ref{sec:circ} gives
$P(s)\ge1$ up to $s=1$.
This proves the assertion for $s=1$. Assume henceforth $s<1$.
Put $V=(1+A^2)(1+B^2)$; then $1+W=V/t$. Write $a,a'$ for the two inputs.

Expand $\XX(a)\XX(a')$ in the square-free monomial basis.
The linear map sending each basis monomial of degree $k$
to $z^k$ gives the polynomial
\[
 H_0(z)=\frac1{d!}\per\big(1-a_u a'_v+z(a_u+a'_v+2ca_ua'_v)\big)
       =\Phi(Az,-Bz,s-2csz).
\]
For $|c|<1$ factor $1+a_u z$ from each row.
The remaining normalized permanent is the polarization of
$\prod_v(1+a'_v z)$ at the arguments
$((1+2ca_u)z-a_u)/(1+a_u z)$. Each fractional linear transformation
has determinant $D_c(a_u)>0$ and preserves the upper
half-plane. By the polarization theorem used in
Section~\ref{sec:ecpair}, $H_0$ is real-rooted.
This extends to $c=\pm1$ by continuity, since $H_0(0)=P(s)>0$.
Write $H_0(z)=P(s)\prod_{k=1}^d(1+b_kz)$
with real $b_k$, appending zeros if $\deg H_0<d$. The square-free
expansion is symmetric in the generators; the coefficient of $z^k$
is $\binom dk$ times the common coefficient in degree $k$. Hence
$\XX(a)\XX(a')=P\XX(b)$.

\lead{Sum and sum of squares}
Write $S=\sum b_k$, $Q_b=\sum b_k^2$, $R_*=r_i+r_j$ and
$M=sL_P V/t>0$ by Section~\ref{sec:eclog}. Then
\begin{align}
 S&=-M R_*,\label{EC:mean}\\
 dW-Q_b-2cS-S^2
   &=2M(1-c^2-r_i r_j)+(sV/t)^2 B_2 R_*^2.\label{EC:second}
\end{align}
Here $r_i+c=(A\alpha+2c)/(1+A^2)$ and $r_j+c=(-B\gamma+2c)/(1+B^2)$.
Put $q=Au_x-Bu_y-2cs=-sVR_*/t$. The first derivative
identities give $S=H_0'(0)/P(s)=qL_P=-MR_*$, proving \eqref{EC:mean}.
Differentiate $H_0(z)=\Phi(Az,-Bz,s-2csz)$ twice:
\[
\begin{aligned}
H_0''(0)={}&A^2\Phi_{xx}+B^2\Phi_{yy}
 +4c^2s^2\Phi_{ss}\\
&-2AB\Phi_{xy}-4Acs\Phi_{xs}
 +4Bcs\Phi_{ys},
\end{aligned}
\]
where all partial derivatives are evaluated at $(0,0,s)$.
Substituting the identities of Section~\ref{sec:ecdiff} and
dividing by $P(s)$ gives
\[
 \frac{H_0''(0)}{P(s)}-q^2\frac{J}{P(s)}
 =-dW+\frac{2sL_P}{t}\big(V+s\alpha\gamma-2c(A\alpha-B\gamma)-4c^2\big).
\]
The parenthesis equals $V(1-(r_i+c)(r_j+c))$. Using
$H_0''(0)/P(s)=S^2-Q_b$, $S=qL_P=-MR_*$ and the definition of $B_2$
gives \eqref{EC:second}.

Since $V\ge(1+s)^2$, Lemma~\ref{EC:curv} yields
\[
 \frac{(sV/t)^2 B_2}{2M}=\frac{V B_2}{2U}\ge\frac34 .
\]

Let $u>0>l$ be the two values of $a$. We prove $\min b\le g(a)\le\max b$.

\lead{A matrix realization for two-valued lists}
By the finite free position theorem
\cite[Definition~5.1 and Lemma~5.4]{MarcusFinite},
choose real symmetric matrices $A_0,B_0$
with spectra $a,a'$ in additive finite free
position. Comparing the coefficient of $xy$ in
$\det(I+xA_0+yB_0)$ gives
\[
 \Tr(A_0B_0)
 =\frac1d\Tr(A_0)\Tr(B_0)=0.
\]
For arbitrary scalars $m_{00},m_{10},m_{01},m_{11}$,
we claim that
\begin{equation}\label{EC:matrix}
 \det(m_{00}I+m_{10}A_0+m_{01}B_0+m_{11}A_0B_0)
  =\E_\pi\prod_{r=1}^d m(a_r,a'_{\pi(r)}),
\end{equation}
where $m(x,y)=m_{00}+m_{10}x+m_{01}y+m_{11}xy$.
Put
\[
 M_0=m_{00}I+m_{10}A_0,\qquad
 M_1=m_{01}I+m_{11}A_0.
\]
First suppose that the scalars are real
and $M_1$ is invertible. Since $A_0$ has
only two eigenvalues, $M_1^{-1}M_0$ is
affine in $A_0$. Finite free position gives
\[
 \begin{aligned}
 \det(M_0+M_1B_0)
 &=\det M_1\,\det(M_1^{-1}M_0+B_0)\\
 &=\E_\pi\prod_{r=1}^d
       m(a_r,a'_{\pi(r)}).
 \end{aligned}
\]
The general identity follows by polynomial continuation.

\lead{Counting below a threshold}
First take $|c|<1$. Scale the second matrix by $0\le y\le1$ and
denote by $b(y)$ the real list from the factorization of
$\XX(a)\XX(ya')$. After replacing $a'$ by $ya'$ in $H_0$,
apply \eqref{EC:matrix} to the factors of $x^d H_0(-1/x)$:
\[
 P(ys)\prod_{k=1}^d(x-b_k(y))
 =\det\big(xI-A_0-(I+(2c+x)A_0)yB_0\big).
\]
For $g=g(a)$, we have
\[
 g-l=\frac{uD_c(l)}{1-ul}>0,\qquad
 u-g=\frac{-lD_c(u)}{1-ul}>0.
\]
The matrix $I+(2c+g)A_0$ is positive definite since on a level
$a_*$ it equals $D_c(a_*)/(1-ul)$. On a fixed neighborhood of $g$
the matrix $I+(2c+x)A_0$ remains positive definite, so the roots
are the zeros, with unchanged multiplicities, of the determinant of
the real symmetric matrix
\[
 N_y(x)=(xI-A_0)(I+(2c+x)A_0)^{-1}-yB_0 .
\]
Near $x=g$, the derivative is
\[
N_y'(x)=D_c(A_0)(I+(2c+x)A_0)^{-2},
\]
which is positive definite. At $g$, $N_y(g)=(u+l)I-A_0-yB_0$, since the scalar fraction interchanges $u$ and $l$.

The number of entries of $b(y)$ strictly below $g$
equals the number of positive eigenvalues of $N_y(g)$,
counted with multiplicity.

At a root $x_0$ near $g$, split along $\ker N_y(x_0)$ and its
orthogonal complement. The complementary block is invertible.
Its Schur complement on the kernel is
$(x-x_0)C+O((x-x_0)^2)$, where $C$ is the positive-definite
compression of $N_y'(x_0)$. Thus the determinant has a zero
of order $\dim\ker N_y(x_0)$, and the positive inertia increases
by exactly that number as $x$ increases.

Fix $y_0$ and take $x_0<g$ sufficiently close to $g$ with
$\det N_{y_0}(x_0)\ne0$. For $y$ near $y_0$ the two counts at
$x_0$ are constant. By the preceding crossing calculation their
difference is unchanged from $x_0$ to $g$, since neither strict count
includes a crossing at $g$ itself. The difference at $g$ is therefore
locally constant in $y$. At $y=0$, $b(0)=a$ and
$N_0(g)=(u+l)I-A_0$, so both counts equal the multiplicity of $l$.
By the multiplicity calculation at $x=g$, the number of entries
equal to $g$ equals $\dim\ker N_y(g)$. Subtracting this and the count
below $g$ from $d$ gives the equality between the count above $g$
and the negative eigenvalue count.

Since $\Tr B_0=\Tr(A_0B_0)=0$ and $u\ne l$, the compressions
of $B_0$ to the two eigenspaces of $A_0$ have trace zero.
By $N_1(g)=(u+l)I-A_0-B_0$, the traces of its compressions to the
$l$- and $u$-eigenspaces are $u$ and $l$ times their dimensions,
respectively. Thus $N_1(g)$ has both a positive and a negative
eigenvalue. We have proved $\min b<g(a)<\max b$.
Interchange the lists to obtain the other threshold.
Limits in the monic polynomial with $P(s)>0$ give the weak
inequalities also for $c=\pm1$.

\lead{The correction}
By \eqref{EC:mean} and the choice of $b_*$, if $R_*>0$ then
$S<0$ and $b_*+c\le\min(r_i,r_j)\le R_*/2$. If $R_*<0$ then
$S>0$ and $b_*+c\ge\max(r_i,r_j)\ge R_*/2$. Thus (also for $R_*=0$)
\[
 R_*(b_*+c)\le R_*^2/2.
\]
Using the expression for $\sum_k(b_k^\circ)^2$
at the beginning of Section~\ref{sec:ecdiff},
equations \eqref{EC:mean}--\eqref{EC:second}
give
\begin{align*}
 \frac{dW-\sum_k(b^\circ_k)^2}{2M}
 &=1-c^2-r_i r_j+\frac{V B_2}{2U}R_*^2-R_*(b_*+c)\\
 &\ge 1-c^2-r_i r_j+\tfrac14 R_*^2\\
 &=1-c^2+\tfrac14(r_i-r_j)^2\ge0 .
\end{align*}
This proves Lemma~\ref{EC:corr} and completes
the proof of Theorem~\ref{EC:pos}, and hence
that of Theorem~\ref{EC:main} by
Section~\ref{sec:circ}.

 \paragraph{Funding.}
The author was supported by the National Research Foundation of Korea (NRF)
grant funded by the Korea government (MSIT) (No. RS-2026-25601245).

\paragraph{AI acknowledgement.}
OpenAI's ChatGPT was used for language and \LaTeX\ editing, manuscript
organization, literature searches, and mathematical exploration, including
suggestions for possible approaches, arguments, and proofs. It was also used
to examine potential gaps and counterexamples. In particular, it assisted
in developing and checking the arguments for the exact-count and
coefficient-positivity results. The author independently verified all
statements, proofs, computations, and references and takes full responsibility
for the originality, accuracy, and integrity of the manuscript.

\end{document}